\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm,amscd}
\usepackage{microtype}
\usepackage[unicode,colorlinks=false,pdfborder={0 0 1},linkbordercolor={1 0 0},
 citebordercolor={0 1 0},urlbordercolor={0 1 1}]{hyperref}
\usepackage{bookmark}
\newcommand*{\NamedRef}[2]{\mbox{\hyperref[#2]{#1~\ref*{#2}}}}

\DeclareMathAlphabet{\IshikiScript}{U}{eus}{m}{n}
\SetMathAlphabet{\IshikiScript}{bold}{U}{eus}{b}{n}
\newcommand*{\Z}{\mathbb{Z}}
\newcommand*{\R}{\mathbb{R}}
\newcommand*{\Nzero}{\Z_{\ge 0}}
\newcommand*{\ind}{\mathbf{1}}
\DeclareMathOperator{\Card}{Card}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\set}{\lbrace}{\rbrace}
\newcommand*{\yoopenball}[3]{\mathrm{U}(#1,#2;#3)}
\newcommand*{\yoclosedball}[3]{\mathrm{B}(#1,#2;#3)}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Met}{Met}
\newcommand*{\yometsp}[1]{\Met(#1)}
\newcommand*{\restr}{\mathord{\upharpoonright}}
\newcommand*{\MetricSpace}[2]{(#1,#2)}
\newcommand*{\SeparableHilbertSpace}{\ell^{2}}
\newcommand*{\ProbabilityMeasures}{\operatorname{\IshikiScript{P}\!rob}}
\DeclareMathOperator{\supp}{supp}
\newcommand*{\DiracProbability}{\delta}
\newcommand*{\Pushforward}{_{*}}
\newcommand*{\yowassp}[1]{\mathrm{W}_{1}(#1)}
\newcommand*{\yowasdis}[1]{\mathrm{W}_{1}[#1]}

\DeclareMathOperator{\dens}{dens}
\newcommand*{\TopWeight}{\mathrm{w}}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\essran}{essran}
\newcommand*{\eps}{\varepsilon}
\newcommand*{\Qcube}{[0,1]^{\Nzero}}
\newcommand*{\HilbertSpace}[1]{\ell^{2}(#1)}
\newcommand*{\Law}{\mathcal{P}}
\newcommand*{\MeasureMap}{T}
\newcommand*{\InverseMeasureMap}{S}
\newcommand*{\ClockMap}{\mathcal{T}}
\newcommand*{\InverseClockMap}{\mathcal{S}}
\newcommand*{\TimeDerivative}[1]{\mathrm{D}#1}
\newcommand*{\LModel}{\mathrm{L}}
\newcommand*{\WModel}{\mathrm{W}}
\newenvironment{useofai}{\medskip\noindent\textbf{Use of AI.}\ }{\par}
\newenvironment{acknowledgements}{%
  \medskip\noindent\textbf{Acknowledgements.}\ }{\par}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\NewCommandCopy{\PaperProofStart}{\proof}
\RenewDocumentCommand{\proof}{O{\proofname}}{\PaperProofStart[\normalfont\bfseries #1]}

\title[Wasserstein spaces and metric-valued $\LModel^p$ spaces]{A note on the topological types\\of Wasserstein spaces\\and metric-valued $\LModel^p$ spaces}
\hypersetup{pdftitle={A note on the topological types of Wasserstein spaces and metric-valued L\unichar{7510} spaces},pdfauthor={Yoshito Ishiki}}
\author{Yoshito Ishiki}
\date{December 20, 2026}
\begin{document}
\begin{abstract}
\relpenalty=10000\relax
Let $(A,d)$ be a nonempty metric space and let $1\le p<\infty$. We study the topological types of the Wasserstein space of Radon probability measures on $A$ and of the space of $A$-valued $\mathrm{L}^p$ functions. If $A$ consists of $r$ points, then the Wasserstein space is homeomorphic to the $(r-1)$-dimensional simplex. If $A$ is infinite and compact, then the Wasserstein space is homeomorphic to the Hilbert cube. The Wasserstein space is homeomorphic to an infinite-dimensional Hilbert space if and only if $A$ is noncompact and completely metrizable. For the function space, we take a Polish space endowed with an atomless Borel probability measure as the domain and consider essentially separably valued functions. The space of $A$-valued $\mathrm{L}^p$ functions is homeomorphic to an infinite-dimensional Hilbert space if and only if $A$ contains at least two points and is completely metrizable. When we change the compatible metric and the exponent, we construct a homeomorphism between the Wasserstein spaces fixing every Dirac measure and a homeomorphism between the function spaces fixing every constant function. To make the two homeomorphisms commute with the passage to pushforward measures, we realize Lacker's weighted normalization by a time change of functions on the unit interval with Lebesgue measure.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{sec:introduction}
In this note,
we collect results on the topological types of Wasserstein spaces and metric-valued
$\LModel^p$
spaces.
For example,
let
$\MetricSpace{A}{d}$
be a metric space consisting of two points and let
$1\le p<\infty$.
The Wasserstein space over
$A$
is homeomorphic to a closed interval,
whereas the space of
$A$-valued
$\LModel^p$
functions on the unit interval with Lebesgue measure is homeomorphic to a separable infinite-dimensional Hilbert space (see \NamedRef{Theorems}{cor:w-finite} and \ref{thm:l-recognition}).
For a nonempty metric space
$\MetricSpace{A}{d}$,
which properties of
$A$
determine the topological types of the two spaces?
We show that changing the compatible metric or the exponent preserves both topological types.
We choose the two homeomorphisms so that they commute with taking pushforward measures.

Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$Q$
be a Polish space,
and let
$\lambda$
be a Borel probability measure on
$Q$.
Consider the maps
$f\colon Q\to A$
which are measurable with respect to the completion of
$\lambda$
and have separable range outside some null set.
We identify two maps if they coincide almost everywhere.
We denote by
$M_\lambda(Q,A)$
the space of these equivalence classes endowed with the topology of convergence in measure.
Fix
$a_0\in A$
and
$1\le p<\infty$.
We denote by
$\LModel^p_{\lambda,d}(Q,A)$
the space of all
$f\in M_\lambda(Q,A)$
satisfying
$\int_Q d(f(q),a_0)^p\,d\lambda(q)<\infty$.
For
$f,g\in\LModel^p_{\lambda,d}(Q,A)$,
we define the \emph{integral metric} by
\[
 \LModel_p[d](f,g)=\left(\int_Q d(f(q),g(q))^p\,d\lambda(q)\right)^{1/p}.
\]

Let
$I=[0,1]$
and let
$m$
be Lebesgue measure on the unit interval.
We abbreviate
$M_m(I,A)$
and
$\LModel^p_{m,d}(I,A)$
to
$M(I,A)$
and
$\LModel^p_d(I,A)$,
respectively.
We denote by
$\ProbabilityMeasures(A)$
the space of Radon probability measures on
$A$
with the weak topology.
The \emph{Wasserstein space}
$\WModel_{p,d}(A)$
consists of the measures
$\mu\in\ProbabilityMeasures(A)$
such that
$\int_A d(a,a_0)^p\,d\mu(a)<\infty$.
We equip it with the Wasserstein metric.

For
$f\in M(I,A)$,
choose a representative and denote the \emph{pushforward measure} of
$m$
under this representative by
$f\Pushforward m$.
We define the map
\[
 \Law\colon M(I,A)\to\ProbabilityMeasures(A),\qquad
 \Law(f)=f\Pushforward m.
\]
For every Borel set
$B\subset A$,
the value
$\Law(f)(B)=m(f^{-1}(B))$
is independent of the choice of the representative.
By \NamedRef{Lemma}{lem:law-moment},
the measure
$\Law(f)$
is Radon,
and if
$f\in\LModel^p_d(I,A)$,
then
$\Law(f)\in\WModel_{p,d}(A)$.

The \emph{density} of
$A$
is the least cardinality of a dense subset of
$A$.
We denote it by
$\dens A$.
Put
$\kappa_A=\max\set{\aleph_0,\dens A}$.

Some of the main theorems below are immediate consequences of known results.
We make no claim of novelty for the individual results.

\medskip\noindent\textbf{Main theorems on the topological types of Wasserstein spaces} (\NamedRef{Theorems}{cor:w-infinite-compact} to \ref{thm:w-recognition}).
If
$A$
is compact,
then
\[
 \WModel_{p,d}(A)\cong
 \begin{cases}
  \Delta^{r-1} & \text{if $A$ consists of $r$ points,}\\
  \Qcube & \text{if $A$ is infinite.}
 \end{cases}
\]
Here
$\Delta^{r-1}$
is the
$(r-1)$-dimensional
simplex and
$\Qcube$
is the \emph{Hilbert cube} endowed with the product topology.
For every infinite cardinal
$\kappa$,
we have
\[
 \WModel_{p,d}(A)\cong\HilbertSpace{\kappa}
\]
if and only if
$A$
is noncompact and completely metrizable and
$\dens A=\kappa$.

In the compact case,
the conclusions follow from known results on
$\ProbabilityMeasures(A)$
endowed with the weak topology (see \NamedRef{Theorem}{thm:radon-compact} and \NamedRef{lemma}{lem:radon-finite}).
To prove sufficiency in the noncompact case,
we choose a complete compatible metric on
$A$
and apply a theorem of Banakh and Radul \cite[Theorem~2.11, p.~984]{BanakhRadul}.
We then use the weighted normalization described below to transfer the result on the topological type of
$\ProbabilityMeasures(A)$
to
$\WModel_{p,d}(A)$.

\medskip\noindent\textbf{Main theorem on the topological type of metric-valued $\LModel^p$ spaces} (\NamedRef{Theorem}{thm:l-recognition}).
Here we assume that
$\lambda$
is atomless.
If
$A$
contains at least two points,
then
\[
 \LModel^p_{\lambda,d}(Q,A)\cong\HilbertSpace{\kappa_A}
\]
if and only if
$A$
is completely metrizable.
In particular,
this homeomorphism exists for every compact metric space
$\MetricSpace{A}{d}$
containing at least two points.
If
$A$
is a singleton,
then so is the function space.
Neither of the two criteria requires that the chosen metric
$d$
be complete.
For example,
if we equip the set
$\Z$
of integers with the usual metric
$d$,
then both
$\WModel_{p,d}(\Z)$
and
$\LModel^p_d(I,\Z)$
are homeomorphic to a separable infinite-dimensional Hilbert space.

For the topology of convergence in measure,
Bessaga and Pełczyński characterized the spaces for which
$M(I,A)$
is homeomorphic to a separable infinite-dimensional Hilbert space (see \cite[Theorem~4.1, p.~608]{BessagaPelczynski1972}).
Niemiec proved that if
$A$
is completely metrizable and contains at least two points,
then
$M_\lambda(Q,A)$
is homeomorphic to a Hilbert space,
even in the nonseparable case (see \cite[Theorem~4.4, p.~1312]{NiemiecMeasurable}).
If
$d$
is bounded,
then the integral metric induces the topology of convergence in measure (see \NamedRef{Lemma}{lem:measure-topology}).
Thus sufficiency in this case follows immediately from known results.
If
$d$
is unbounded,
we use the time change described below to reduce the problem to the case of convergence in measure.
Necessity follows from the closedness of the set of constant functions (see \NamedRef{Lemma}{lem:closed-constants}).

\medskip\noindent\textbf{Weighted normalization of measures.}
For
$a\in A$
put
$w(a)=1+d(a,a_0)^p$.
For each
$\mu\in\WModel_{p,d}(A)$,
let
$w\mu$
denote the measure with density
$w$
with respect to
$\mu$.
For separable metric spaces,
Lacker used the homeomorphism
\[
 \MeasureMap_{p,d}\colon\WModel_{p,d}(A)\to\ProbabilityMeasures(A),
 \qquad \MeasureMap_{p,d}\mu=\frac{w\mu}{\int_A w\,d\mu}
\]
(see \cite[arXiv v3, Appendix~A, p.~29, immediately after Proposition~A.1]{Lacker2015}).
We verify that this map is a homeomorphism for Radon probability measures on an arbitrary metric space (see \NamedRef{Theorem}{thm:weighted-w}).

\medskip\noindent\textbf{Main theorem on time changes and pushforward measures} (\NamedRef{Theorem}{thm:time-change}).
Two functions may have the same pushforward measure and take their values in different orders.
We realize the normalization on the function space by changing the time spent at each value while preserving the order.
For
$f\in\LModel^p_d(I,A)$
and
$t\in I$,
we define the new time
$F_f(t)$
by
\[
 F_f(t)=\frac{\int_0^t w(f(u))\,dm(u)}{\int_I w(f(u))\,dm(u)}.
\]
Then the map
$\ClockMap_{p,d}$
defined by
$\ClockMap_{p,d}f=f\circ F_f^{-1}$
is a homeomorphism and makes the following diagram commute.
\[
 \begin{CD}
 \LModel^p_d(I,A) @>{\ClockMap_{p,d}}>> M(I,A)\\
 @V{\Law}VV @VV{\Law}V\\
 \WModel_{p,d}(A) @>{\MeasureMap_{p,d}}>> \ProbabilityMeasures(A)
 \end{CD}
\]
The left vertical map is the restriction of
$\Law$
to
$\LModel^p_d(I,A)$.
The map
$\ClockMap_{p,d}$
fixes every constant function and maps the set of equivalence classes of functions with finite range onto itself.
For
$g\in M(I,A)$,
the inverse time change uses the weight
$u\mapsto 1/w(g(u))$
on
$I$.

The Skorokhod representation of Bogachev and Kolesnikov,
discussed in \hyperref[subsec:time-change]{Subsection~\ref*{subsec:time-change}},
assigns to each probability measure a single function with that pushforward measure.
For each
$\mu\in\WModel_{p,d}(A)$,
the map
$\ClockMap_{p,d}$
maps the set of all functions with pushforward measure
$\mu$
homeomorphically onto the set of all functions with pushforward measure
$\MeasureMap_{p,d}\mu$.

\medskip
The following example of integer-valued functions illustrates how the time change reflects the difference between the two modes of convergence.

\begin{example}\label{ex:short-interval}
Let
$\MetricSpace{\Z}{d}$
be the space of integers with the usual metric and put
$a_0=0$.
For each
$n\in\Nzero$,
define
$f_n\colon I\to\Z$
to be
$2^n$
on
$[0,2^{-np}]$
and
$0$
elsewhere.
Then
$f_n$
converges in measure to the zero function
$c_0$,
whereas
$\LModel_p[d](f_n,c_0)=1$.
The interval on which
$\ClockMap_{p,d}f_n$
takes the value
$2^n$
has length
$(1+2^{-np})/2$.
\end{example}
\begin{proof}[Proof of \NamedRef{Example}{ex:short-interval}]
The set on which
$f_n$
is nonzero has measure
$2^{-np}\to0$,
and
\[
 \LModel_p[d](f_n,c_0)^p=2^{np}2^{-np}=1.
\]
Hence
$\int_I w(f_n(u))\,dm(u)=2$.
The right endpoint of the interval on which the function takes the value
$2^n$
after the time change is
\[
 F_{f_n}(2^{-np})=\frac{(1+2^{np})2^{-np}}{2}=\frac{1+2^{-np}}2,
\]
and the left endpoint is
$0$.
Thus
$\ClockMap_{p,d}f_n$
does not converge in measure to
$c_0$.
\end{proof}

The case of integer-valued functions arose in two questions on MathOverflow.
Majer in 2023 and Cosine in 2025 asked whether
$\LModel^2_d(I,\Z)$
with the usual metric on
$\Z$
is homeomorphic to a separable infinite-dimensional Hilbert space (see \cite[Question~456730]{Majer2023} and \cite[Question~500183]{Cosine2025}).
As Banakh pointed out in his answer to the latter question (see \cite[Answer~500205]{Cosine2025}),
the topology of convergence in measure on this space is strictly weaker than the
$\LModel^2$
topology (see \NamedRef{Example}{ex:short-interval}).
By \NamedRef{Theorem}{thm:l-recognition},
$\LModel^2_d(I,\Z)$
is indeed homeomorphic to
$\SeparableHilbertSpace$.

\medskip\noindent\textbf{Main theorems on the topological types of pairs} (\NamedRef{Theorems}{cor:dirac-fixed-pairs} and \ref{cor:constants-fixed-pairs}).
Let
$X,Y$
be topological spaces,
and let
$B\subset X$
and
$C\subset Y$
be subspaces.
A homeomorphism
$H\colon X\to Y$
satisfying
$H(B)=C$
is called a \emph{homeomorphism of pairs} from
$(X,B)$
to
$(Y,C)$.
For the spaces of measures and functions we require more.
The homeomorphisms will fix each Dirac measure and each constant function,
respectively.
Let
$e$
be another compatible metric on
$A$
and let
$1\le q<\infty$.
We use the same base point
$a_0$
for the two normalizations and put
$\InverseMeasureMap_{q,e}=\MeasureMap_{q,e}^{-1}$.
Then the map
\[
 U=\InverseMeasureMap_{q,e}\circ \MeasureMap_{p,d}\colon\WModel_{p,d}(A)\to\WModel_{q,e}(A)
\]
is a homeomorphism fixing every Dirac measure.
Next let
$Q$
be a Polish space and let
$\lambda$
be an atomless Borel probability measure on
$Q$.
If
$A$
contains at least two points,
then there exists a homeomorphism
\[
 V\colon\LModel^p_{\lambda,d}(Q,A)\to\LModel^q_{\lambda,e}(Q,A)
\]
which fixes every constant function and has the following property.
For every
$f\in\LModel^p_{\lambda,d}(Q,A)$
we have
\[
 (Vf)\Pushforward\lambda=U(f\Pushforward\lambda).
\]
Thus the topological type of each pair,
with the set of Dirac measures or the set of constant functions as its distinguished subspace,
is independent of the choice of a compatible metric and of the exponent.
Here we do not assume that
$A$
is completely metrizable.

It follows immediately from Lacker's formula that
$U$
fixes every Dirac measure.
On the interval
$I$,
the composition
$\ClockMap_{q,e}^{-1}\circ\ClockMap_{p,d}$
of the two time changes fixes every constant function and is compatible with
$U$
via the pushforward maps in the diagram.
We transfer this composition to
$(Q,\lambda)$
to obtain
$V$
(see \NamedRef{Lemma}{lem:domain-transfer}).

\medskip\noindent\textbf{Organization.}
In \NamedRef{Section}{sec:preliminaries} we define the spaces of functions and probability measures and recall the results used to determine their topological types.
In \NamedRef{Section}{sec:wasserstein} we use weighted normalization to prove \NamedRef{Theorem}{cor:dirac-fixed-pairs} and determine the topological types of Wasserstein spaces.
In \NamedRef{Section}{sec:measurable} we establish \NamedRef{Lemma}{lem:clock-composition} and present the \hyperref[subsec:proof-time-change]{proof of Theorem~\ref*{thm:time-change}}.
We then prove \NamedRef{Theorems}{thm:l-recognition} and \ref{cor:constants-fixed-pairs} by transferring the construction to atomless probability spaces.
Finally,
we study the absolute retract property,
the completeness of the integral metric,
and the images of the original spaces in their metric completions.

\medskip\noindent\textbf{Conventions and notation.}
We denote the cardinality of a set
$S$
by
$\Card(S)$.
The natural numbers start at
$0$,
and we write
$\Nzero=\set{0,1,2,\ldots}$.
Unless otherwise stated,
we index sequences by
$\Nzero$.
We denote by
$\yometsp{A}$
the set of all metrics compatible with the topology of
$A$.
For a cardinal
$\kappa$,
we denote by
$\HilbertSpace{\kappa}$
the Hilbert space of all families
$x=\set{x_\alpha}_{\alpha<\kappa}$
of real numbers such that
$\sum_{\alpha<\kappa}\abs{x_\alpha}^2<\infty$.
Put
$\SeparableHilbertSpace=\HilbertSpace{\aleph_0}$.
All metrizable spaces are Hausdorff,
all metrics are finite,
and all Hilbert spaces are real.
The symbol
$\cong$
denotes homeomorphism.
We consider Radon probability measures and essentially separably valued functions.
In spaces of measurable functions we identify functions which coincide almost everywhere.
Unless otherwise stated,
the exponent
$p$
is finite and at least
$1$.
We consider absolute retracts in the category of metrizable spaces.

\begin{useofai}
OpenAI Codex was used to search the literature,
explore constructions and proofs,
draft the English manuscript,
and translate and expand it in Japanese.
Some of the arguments in this note were obtained with this assistance.
OpenAI Codex based on GPT-6 was used to organize the note,
revise the notation,
translate the revised Japanese text into English,
and prepare the \LaTeX{} source.
\end{useofai}

\begin{acknowledgements}
The author was supported by JSPS KAKENHI Grant Number JP24KJ0182.
\end{acknowledgements}
\section{Spaces of measurable functions and probability measures}\label{sec:preliminaries}
The time change leads us to compare the integral metric with the topology of convergence in measure on the function space,
and the Wasserstein metric with the weak topology on the space of pushforward measures.
In this section we define these topologies and state two criteria which we shall apply by means of homeomorphisms.

A topological space is said to be \emph{$\sigma$-compact} if it is a countable union of compact sets.
Let
$Y$
be a topological space.
We denote the \emph{closure} of a subset
$B$
in
$Y$
by
$\cl_Y(B)$.
We omit the subscript when the ambient space is clear.

\subsection{The integral metric and the Wasserstein metric}
To specify the domain and range of the time change,
we first fix our notation for metrics and measures.

Let
$\MetricSpace{Y}{\rho}$
be a nonempty metric space.
For
$x\in Y$
and
$r>0$,
we denote the \emph{open ball} centered at
$x$
of radius
$r$
by
$\yoopenball{x}{r}{\rho}=\set{y\in Y\mid\rho(x,y)<r}$.
We denote the \emph{closed ball} with the same center and radius by
$\yoclosedball{x}{r}{\rho}=\set{y\in Y\mid\rho(x,y)\le r}$.
For a nonempty subset
$C\subset Y$
and
$x\in Y$,
we define the \emph{distance function} by
\[
 \rho(\,\cdot\,,C)\colon Y\to[0,\infty),\qquad
 \rho(x,C)=\inf_{c\in C}\rho(x,c).
\]
The \emph{diameter} is
$\diam\MetricSpace{Y}{\rho}=\sup_{x,y\in Y}\rho(x,y)$,
where we allow the value
$\infty$.
For a subset
$C\subset Y$,
we denote by
$\ind_C\colon Y\to\set{0,1}$
the \emph{indicator function} of
$C$,
which takes the value
$1$
on the set and
$0$
elsewhere.
We denote the \emph{identity map} of
$Y$
by
$\id_Y$
and omit the subscript when the space is clear.

\begin{definition}\label{def:compatible-metric}
Let
$A$
be a metrizable space.
A metric inducing its topology is called a \emph{compatible metric}.
We denote by
$\yometsp{A}$
the set of all compatible metrics on this space.
\end{definition}

\begin{definition}\label{def:metric-models}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$a_0\in A$,
and let
$1\le p<\infty$.
A Borel probability measure
$\mu$
on
$A$
is said to be \emph{Radon} if for each Borel set
$C\subset A$
we have
\[
 \mu(C)=\sup\set{\mu(K)\mid K\subset C,\ K\text{ is compact}}.
\]
We denote by
$\ProbabilityMeasures(A)$
the space of all such measures endowed with the weakest topology for which integration against every bounded continuous real-valued function is continuous.
This topology is called the \emph{weak topology}.
Thus a sequence
$\set{\mu_n}_{n\in\Nzero}$
in
$\ProbabilityMeasures(A)$
\emph{converges weakly} to
$\mu\in\ProbabilityMeasures(A)$
if and only if for every bounded continuous function
$h\colon A\to\R$
we have
$\int_Ah\,d\mu_n\to\int_Ah\,d\mu$.
For
$\mu\in\ProbabilityMeasures(A)$,
we call
$\int_A d(a,a_0)^p\,d\mu(a)$
the \emph{moment of order
$p$} about the base point
$a_0$.
We denote by
$\WModel_{p,d}(A)$
the set of all
$\mu$
for which this moment is finite.
For
$\mu,\nu\in \WModel_{p,d}(A)$,
a \emph{coupling} is a Radon probability measure on
$A\times A$
whose first and second marginals are
$\mu$
and
$\nu$,
respectively.
We denote the set of all such measures by
$\Gamma(\mu,\nu)$.
We define the \emph{Wasserstein metric}
$\WModel_p[d]\colon \WModel_{p,d}(A)\times \WModel_{p,d}(A)\to[0,\infty)$
for
$\mu,\nu\in \WModel_{p,d}(A)$
by
\begin{equation}\label{eq:transport-cost}
\WModel_{p}[d](\mu,\nu)
=\inf_{\pi\in\Gamma(\mu,\nu)}
\left(\int_{A\times A}d(a,b)^p\,d\pi(a,b)\right)^{1/p}.
\end{equation}
We call
$\WModel_{p,d}(A)$
endowed with this metric the \emph{Wasserstein space} over
$\MetricSpace{A}{d}$.
We do not assume that the infimum is attained.

Let
$Q$
be a \emph{Polish space},
that is,
a separable completely metrizable space,
and let
$\lambda$
be a Borel probability measure on
$Q$.
We consider measurability of functions on
$Q$
with respect to the completion of
$\lambda$,
which we also denote by
$\lambda$.
We equip the target
$A$
with its Borel
$\sigma$-algebra.
A measurable map
$f\colon Q\to A$
is said to be \emph{essentially separably valued} if there exists a null set
$N\subset Q$
such that
$f(Q\setminus N)$
is separable.
We identify two such maps if they coincide almost everywhere.
We denote by
$M_\lambda(Q,A)$
the space of their equivalence classes endowed with the topology of convergence in measure.
By replacing the values on the exceptional null set by
$a_0$,
we obtain a representative with separable range.
We use the same notation for such a representative and its class.
For
$f\in M_\lambda(Q,A)$,
we say that a sequence
$\set{f_n}_{n\in\Nzero}$
in this space \emph{converges in measure} to
$f$
if for each
$\eps>0$
we have
\[
 \lambda\set{q\in Q\mid d(f_n(q),f(q))>\eps}\longrightarrow0.
\]
The set of all elements
$f$
of
$M_\lambda(Q,A)$
satisfying
$\int_Q d(f(q),a_0)^p\,d\lambda(q)<\infty$
is called the \emph{space of
$A$-valued
$\LModel^p$
functions} and is denoted by
$\LModel^p_{\lambda,d}(Q,A)$.
We define the \emph{integral metric}
$\LModel_p[d]\colon \LModel^p_{\lambda,d}(Q,A)\times \LModel^p_{\lambda,d}(Q,A)\to[0,\infty)$
for
$f,g\in \LModel^p_{\lambda,d}(Q,A)$
by
\[
\LModel_{p}[d](f,g)
=\left(\int_Qd(f(q),g(q))^p\,d\lambda(q)\right)^{1/p}.
\]
For each
$a\in A$,
let
$\DiracProbability_a$
be the \emph{Dirac measure} at
$a$
and let
$c_a$
be the class of the constant function with value
$a$.
Thus for every Borel set
$C\subset A$
we have
$\DiracProbability_a(C)=\ind_C(a)$.
We define the maps
\[
 \DiracProbability_A\colon A\to \WModel_{p,d}(A),\quad a\mapsto\DiracProbability_a,
 \qquad c_A\colon A\to \LModel^p_{\lambda,d}(Q,A),\quad a\mapsto c_a.
\]
We call
$\DiracProbability_A$
the \emph{Dirac embedding} and
$c_A$
the \emph{constant embedding}.
When the target spaces are
$\ProbabilityMeasures(A)$
and
$M_\lambda(Q,A)$,
respectively,
we use the same notation
$\DiracProbability_A,c_A$.
\end{definition}

When the target is nonseparable,
we must check the measurability of the integrand in the definition of the integral metric.
\begin{lemma}\label{lem:measurable-distance}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space and let
$(Q,\lambda)$
be a probability space as in \NamedRef{Definition}{def:metric-models}.
For
$f,g\in M_\lambda(Q,A)$,
take representatives with separable ranges.
Then the map
$q\mapsto d(f(q),g(q))$
is measurable.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:measurable-distance}]
Since
$S=f(Q)\cup g(Q)$
is separable and metrizable,
it has a countable base
$\mathcal U$.
The product
$S\times S$
has a countable base
$\set{U\times V\mid U,V\in\mathcal U}$.
Define
$F\colon Q\to S\times S$
by
$F(q)=(f(q),g(q))$.
For all
$U,V\in\mathcal U$,
the set
$F^{-1}(U\times V)=f^{-1}(U)\cap g^{-1}(V)$
is measurable.
Every open set in
$S\times S$
is a countable union of such rectangles.
Hence
$F$
is measurable,
and so is
$(d\restr_{S\times S})\circ F$.
\end{proof}

The formula \eqref{eq:transport-cost} defines a metric even when
$\MetricSpace{A}{d}$
is neither complete nor separable.
\begin{theorem}[{Mardare, Panangaden, and Plotkin \cite[Lemma~2.2, Theorem~2.6, pp.~4, 6]{MardarePanangadenPlotkin2018}}]\label{thm:radon-transport-metric}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space and let
$1\le p<\infty$.
Then \eqref{eq:transport-cost} defines a metric on
$\WModel_{p,d}(A)$.
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{thm:radon-transport-metric}]
Fix
$\mu,\nu\in\WModel_{p,d}(A)$.
In Theorem~2.6 of Mardare,
Panangaden,
and Plotkin,
the infimum is taken over all Borel probability measures with marginals
$\mu,\nu$.
By Lemma~2.2 of the same paper,
every such measure is Radon.
Thus the set of admissible measures is precisely
$\Gamma(\mu,\nu)$.
\end{proof}

Following Ishiki \cite[Sections~2.4.2--2.4.3]{IshikiExtensor},
we use upright letters
$\WModel$
and
$\LModel$
for both the spaces and their metrics.
We also follow the notation
$\yowasdis{d}$
and
$\LModel[d]$
of that paper.
For a finite exponent
$p$
we write
$\WModel_p[d]$
and
$\LModel_p[d]$,
where the metric in brackets is the metric on the target.
In particular,
$\LModel_1[d]$
corresponds to
$\LModel[d]$
in that paper.
The domain of integration and the measure are those of the
$\LModel^p$
space under consideration.

Let
$S,T$
be measurable spaces,
let
$f\colon S\to T$
be a measurable map,
and let
$\mu$
be a measure on
$S$.
We define the \emph{pushforward measure}
$f\Pushforward\mu$
on
$T$
by setting for every measurable set
$C\subset T$
\[
 (f\Pushforward\mu)(C)=\mu(f^{-1}(C)).
\]
If
$\mu$
is a probability measure,
we call
$f$
a \emph{random variable},
and
$f\Pushforward\mu$
is a probability measure on
$T$.
Since measurable maps which coincide almost everywhere with respect to
$\mu$
have the same pushforward measure,
the measure
$f\Pushforward\mu$
depends only on the equivalence class of
$f$.
For a nonnegative integrable function
$w\colon S\to[0,\infty)$,
we denote the measure with density
$w$
with respect to
$\mu$
by
$w\mu$.
For each measurable set
$C\subset S$
we have
$(w\mu)(C)=\int_Cw\,d\mu$.
The \emph{support}
$\supp\mu$
of a Borel measure
$\mu$
on a topological space is the set of all points each of whose open neighborhoods has positive measure.
For a topological space
$Y$
and a continuous function
$h\colon Y\to\R$,
the \emph{support}
$\supp h$
is the closure of
$\set{y\in Y\mid h(y)\ne0}$.
A probability measure
$\mu$
on
$A$
is said to be \emph{finitely supported} if there exist a positive integer
$r$,
points
$a_0,\ldots,a_{r-1}\in A$,
and nonnegative real numbers
$t_0,\ldots,t_{r-1}$
such that
\[
 \mu=\sum_{j=0}^{r-1} t_j\DiracProbability_{a_j},
 \qquad \sum_{j=0}^{r-1}t_j=1.
\]

The choice of a base point in the moment condition does not affect the resulting set.
\begin{lemma}\label{lem:basepoint-independence}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$(Q,\lambda)$
be a probability space as in \NamedRef{Definition}{def:metric-models},
and let
$1\le p<\infty$.
Then the moment conditions for
$\WModel_{p,d}(A)$
and
$\LModel^p_{\lambda,d}(Q,A)$
are independent of the choice of the base point
$a_0\in A$.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:basepoint-independence}]
Take
$a_0,a_1\in A$
and
$\mu\in\ProbabilityMeasures(A)$.
By the triangle inequality and Minkowski's inequality,
we have
\[
 \left(\int_A d(a,a_1)^p\,d\mu(a)\right)^{1/p}
 \le\left(\int_A d(a,a_0)^p\,d\mu(a)\right)^{1/p}+d(a_0,a_1).
\]
Thus finiteness of the moment about
$a_0$
implies finiteness of the moment about
$a_1$.
Interchanging the base points proves the converse.
For
$f\in M_\lambda(Q,A)$
we likewise obtain
\[
 \left(\int_Q d(f(q),a_1)^p\,d\lambda(q)\right)^{1/p}
 \le \left(\int_Q d(f(q),a_0)^p\,d\lambda(q)\right)^{1/p}+d(a_0,a_1).
\]
Interchanging
$a_0$
and
$a_1$
proves the assertion for functions.
\end{proof}
We use \eqref{eq:transport-cost} and the definition of the integral metric to verify that the two embeddings preserve distances.
\begin{lemma}\label{lem:natural-isometry-measure-topology}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$(Q,\lambda)$
be a probability space as in \NamedRef{Definition}{def:metric-models},
and let
$1\le p<\infty$.
Then
$\DiracProbability_A$
and
$c_A$
are isometric embeddings with respect to
$\WModel_p[d]$
and
$\LModel_p[d]$,
respectively.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:natural-isometry-measure-topology}]
Let
$a,b\in A$.
The only coupling of
$\DiracProbability_a,\DiracProbability_b$
is
$\DiracProbability_{(a,b)}$.
The distance between the values of
$c_a,c_b$
is identically
$d(a,b)$.
Hence
\[
 \WModel_p[d](\DiracProbability_a,\DiracProbability_b)=d(a,b)=\LModel_p[d](c_a,c_b).\qedhere
\]
\end{proof}

For a bounded metric the moment condition is automatic.
We now compare the topology of the integral metric with convergence in measure.
\begin{lemma}\label{lem:measure-topology}
Let
$A$
be a nonempty metrizable space and let
$(Q,\lambda)$
be a probability space as in \NamedRef{Definition}{def:metric-models}.
Let
$1\le p<\infty$.
If
$\rho$
is a bounded compatible metric on
$A$,
then the integral metric
$\LModel_p[\rho]$
on
$M_\lambda(Q,A)$
metrizes convergence in measure with respect to any compatible metric on
$A$.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:measure-topology}]
For every bounded compatible metric
$\rho$,
the metric
$\LModel_1[\rho]$
induces the topology of convergence in measure.
This topology is independent of the choice of
$\rho$
(see Niemiec \cite[Definition~2.1, pp.~1305--1306]{NiemiecMeasurable}).
By \NamedRef{Definition}{def:metric-models},
we can take representatives with separable ranges.
Let
$d$
be any compatible metric and put
$b=\min\set{1,d}$.
For
$f,g\in M_\lambda(Q,A)$
and
$0<\eps<1$,
we have
$\set{q\in Q\mid b(f(q),g(q))>\eps}=\set{q\in Q\mid d(f(q),g(q))>\eps}$.
Thus convergence in measure with respect to
$b$
coincides with convergence in measure with respect to
$d$.
For an arbitrary
$p$,
take
$D>0$
such that
$\rho\le D$.
Every
$f\in M_\lambda(Q,A)$
has finite moment of order
$p$.
Since
$\lambda(Q)=1$
and
$\rho^p\le D^{p-1}\rho$,
for all
$f,g\in M_\lambda(Q,A)$
we have
\[
 \LModel_1[\rho](f,g)\le\LModel_p[\rho](f,g),
 \qquad \LModel_p[\rho](f,g)^p\le D^{p-1}\LModel_1[\rho](f,g).
\]
Thus the two metrics induce the same topology.
\end{proof}
We shall use the fact that every Borel map from a Polish space into a metric space has separable range (see \cite[Lemma~6.10.16]{Bogachev}).

For nonempty metric spaces
$\MetricSpace{A}{d}$
and
$\MetricSpace{B}{b}$,
write
$\yowassp{A}=\WModel_{1,d}(A)$
and
$\yowassp{B}=\WModel_{1,b}(B)$
when the metrics are clear.
Let
$u\colon\MetricSpace{A}{d}\to\MetricSpace{B}{b}$
be a
$1$-Lipschitz
map.
Then the map
\[
 u\Pushforward\colon\yowassp{A}\to\yowassp{B},\qquad
 \mu\mapsto u\Pushforward\mu
\]
is
$1$-Lipschitz.
Namely,
for all
$\mu,\nu\in\yowassp{A}$
we have
\[
 \yowasdis{b}(u\Pushforward\mu,u\Pushforward\nu)
 \le \yowasdis{d}(\mu,\nu).
\]
If
$u$
is an isometric embedding,
then so is
$u\Pushforward$
(see \cite[arXiv version, Lemmas~2.4.4--2.4.5, p.~11]{FritzPerrone2019}).
For each
$a\in A$,
we have
$u\Pushforward\DiracProbability_a=\DiracProbability_{u(a)}$.
In the category of complete metric spaces and
$1$-Lipschitz
maps,
Fritz and Perrone express this identity as the naturality of the Dirac embedding
$u\Pushforward\circ\DiracProbability_A=\DiracProbability_B\circ u$
(see \cite[arXiv version, Definition~4.3.1, p.~27]{FritzPerrone2019}).
We also consider the isometric embedding induced by the inclusion of an incomplete space into its completion for an arbitrary finite exponent and characterize its image (see \NamedRef{Propositions}{prop:actual-completions} and \ref{prop:measure-image}).

We shall use the following metrization of the weak topology to compare measures on a space and on its completion.
\begin{lemma}[{Banakh \cite[English translation, Lemma~4.3, p.~94]{Banakh1995ProbabilityII}, Banakh--Radul \cite[p.~978]{BanakhRadul}}]\label{lem:bounded-weak}
Let
$\MetricSpace{A}{\rho}$
be a bounded metric space.
Then the metric
$\yowasdis{\rho}$
on
$\ProbabilityMeasures(A)$
induces the weak topology.
We assume neither completeness nor separability of
$A$.
\end{lemma}

\subsection{The weak topology and the topology of convergence in measure}
We recall the results on the topological types of spaces of measures and functions without a moment condition.

\begin{definition}\label{def:complete-metrization}
A topological space
$A$
is said to be \emph{completely metrizable} if there exists a complete compatible metric on
$A$.
\end{definition}

We distinguish complete metrizability of a space from completeness of a particular metric.
This distinction allows us to determine the topological type even if the chosen metric is incomplete.
We shall use the following theorems.

\begin{theorem}[{Banakh--Radul \cite[Theorem~2.11, p.~984]{BanakhRadul}}]\label{thm:radon-recognition}
Let
$A$
be a nonempty completely metrizable space.
Put
$\kappa=\dens A$.
If
$A$
is noncompact,
then
$\ProbabilityMeasures(A)\cong\HilbertSpace{\kappa}$.
\end{theorem}

Since the space of probability measures on an infinite compact metric space is an infinite-dimensional compact convex set,
Niemiec deduced the following result from Keller's theorem (see \cite[arXiv version, Theorem~2.1 and the passage immediately following it, pp.~4--5]{NiemiecExtension2014}).

\begin{theorem}[{See Banakh--Radul \cite[p.~973]{BanakhRadul}}]\label{thm:radon-compact}
Let
$A$
be an infinite compact metrizable space.
Then
$\ProbabilityMeasures(A)\cong\Qcube$.
\end{theorem}

For a finite space the masses of the individual points serve as coordinates.
\begin{lemma}\label{lem:radon-finite}
Let
$A$
be a discrete space consisting of
$r$
points,
where
$r\ge1$.
Then
$\ProbabilityMeasures(A)$
is homeomorphic to the
$(r-1)$-dimensional
simplex.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:radon-finite}]
Write
$A=\set{a_0,\ldots,a_{r-1}}$
and put
$\Delta^{r-1}=\set{t\in[0,1]^r\mid \sum_{j=0}^{r-1}t_j=1}$.
The maps
\[
 \begin{aligned}
  \ProbabilityMeasures(A)&\to\Delta^{r-1},& \mu&\mapsto(\mu(\set{a_j}))_{j=0}^{r-1},\\
  \Delta^{r-1}&\to\ProbabilityMeasures(A),& t&\mapsto\sum_{j=0}^{r-1}t_j\DiracProbability_{a_j}
 \end{aligned}
\]
are inverses of each other.
The first map is continuous since the indicator of each singleton is continuous.
For
$t\in\Delta^{r-1}$
and
$h\colon A\to\R$,
we have
\[
 \int_A h\,d\left(\sum_{j=0}^{r-1}t_j\DiracProbability_{a_j}\right)
 =\sum_{j=0}^{r-1}t_j h(a_j).
\]
The right-hand side is continuous in
$t$,
so the second map is continuous in the weak topology.
\end{proof}

We next recall the two properties of the measure on the domain which enter the classification of function spaces.
Let
$(\Omega,\mathcal M,\mu)$
be a finite measure space.
For
$E,F\in\mathcal M$,
the \emph{symmetric difference} is
$E\mathbin{\triangle}F=(E\setminus F)\cup(F\setminus E)$.
The \emph{measure algebra} of
$\mu$
is the metric space obtained by identifying sets for which
$\mu(E\mathbin{\triangle}F)=0$
and taking
$\mu(E\mathbin{\triangle}F)$
as the distance between their classes.
A measurable set
$E$
of positive measure is called an \emph{atom} if each of its measurable subsets has measure
$0$
or
$\mu(E)$.
A measure is \emph{atomless} if it has no atoms.

A metrizable space
$Y$
is called an \emph{absolute retract} (AR) if,
whenever
$Y$
is embedded as a closed subspace of a metrizable space,
there exists a continuous map from the ambient space to
$Y$
whose restriction to
$Y$
is the identity.
Such a map is called a \emph{retraction}.
If we require a retraction from some open neighborhood of
$Y$,
we obtain the definition of an \emph{absolute neighborhood retract} (ANR).

The \emph{weight} of a space
$Y$,
denoted by
$\TopWeight(Y)$,
is the least cardinality of a base for its topology.
For a nonzero finite measure
$\mu$,
we denote the weight of its measure algebra by
$\TopWeight(\mu)$.
In the following theorems,
$M_\mu(\Omega,A)$
denotes the space of equivalence classes of measurable functions with separable range,
endowed with the topology of convergence in measure.

\begin{theorem}[{Niemiec \cite[Theorem~4.4]{NiemiecPreprint}}]\label{thm:measurable-recognition}
Let
$(\Omega,\mathcal M,\mu)$
be a nonzero finite atomless measure space and let
$A$
be a nonempty metrizable space.
Then
$M_\mu(\Omega,A)$
is an absolute retract.
\end{theorem}

\begin{theorem}[{Niemiec \cite[Theorem~4.9]{NiemiecPreprint}, \cite[Theorem~4.4]{NiemiecMeasurable}}]\label{thm:measurable-hilbert}
Let
$(\Omega,\mathcal M,\mu)$
be a nonzero finite atomless measure space and let
$A$
be a metrizable space.
If
$A$
is completely metrizable and contains at least two points,
then
\[
 M_\mu(\Omega,A)\cong\HilbertSpace{\max\set{\TopWeight(\mu),\TopWeight(A)}}.
\]
\end{theorem}
For the standard interval
$I$,
Bessaga and Pełczyński \cite[Theorem~4.1, p.~608]{BessagaPelczynski1972} proved that
$M(I,A)\cong\SeparableHilbertSpace$
if and only if
$A$
is separable,
completely metrizable,
and contains at least two points.
We use \NamedRef{Theorem}{thm:measurable-hilbert} to treat nonseparable targets and general finite atomless measures.
\section{Topological types of Wasserstein spaces and weighted normalization}\label{sec:wasserstein}
In this section we study the topological type of the Wasserstein space over
$A$.
We first use Lacker's normalization to construct a homeomorphism fixing every Dirac measure when we change the compatible metric and the exponent.
We then determine the topological type in the compact case and characterize the spaces for which the Wasserstein space is homeomorphic to an infinite-dimensional Hilbert space.

\subsection{Main Theorem~\ref*{cor:dirac-fixed-pairs} on weighted normalization and Dirac measures}
After multiplication by the weight,
the integral of a bounded continuous function involves the distance from the base point raised to the power
$p$.
We thus consider the convergence of integrals of continuous functions with this growth.

\begin{theorem}[{Villani \cite[2006 manuscript, Definition~6.6, Theorem~6.7, p.~77]{VillaniOT2006}}]\label{thm:polish-convergence}
Let
$\MetricSpace{Y}{b}$
be a complete separable metric space,
let
$y_0\in Y$,
and let
$1\le p<\infty$.
Take
$\nu\in\WModel_{p,b}(Y)$
and a sequence
$\set{\nu_n}_{n\in\Nzero}$
in
$\WModel_{p,b}(Y)$.
Then
$\WModel_p[b](\nu_n,\nu)\to0$
if and only if
$\nu_n$
converges weakly to
$\nu$
and
\[
 \int_Y b(y,y_0)^p\,d\nu_n(y)\longrightarrow\int_Y b(y,y_0)^p\,d\nu(y).
\]
Under weak convergence,
convergence of these moments is equivalent to
\[
 \lim_{R\to\infty}\limsup_{n\to\infty}\int_{\set{y\in Y\mid b(y,y_0)\ge R}} b(y,y_0)^p\,d\nu_n(y)=0.
\]
\end{theorem}

For complete metric spaces,
including nonseparable ones,
Mardare,
Panangaden,
and Plotkin proved the following equivalence (see \cite[Theorems~2.11--2.12, pp.~8--9]{MardarePanangadenPlotkin2018}).
Since we do not assume completeness,
we choose a separable subspace of full measure for every term of the sequence and for its limit,
and apply \NamedRef{Theorem}{thm:polish-convergence} to the completion of this subspace.

\begin{lemma}\label{lem:moment-convergence}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$a_0\in A$,
and let
$1\le p<\infty$.
Take
$\mu\in\WModel_{p,d}(A)$
and a sequence
$\set{\mu_n}_{n\in\Nzero}$
in
$\WModel_{p,d}(A)$.
Then the following three conditions are equivalent.
\begin{enumerate}
\renewcommand*{\theenumi}{\textup{(B\arabic{enumi})}}
\renewcommand*{\labelenumi}{\theenumi}
\item\label{item:moment-w}
$\WModel_{p}[d](\mu_n,\mu)\to0$.
\item\label{item:moment-weak} The sequence
$\mu_n$
converges weakly to
$\mu$
and
$\int_A d(a,a_0)^p\,d\mu_n(a)\to\int_A d(a,a_0)^p\,d\mu(a)$.
\item\label{item:moment-tests} For every continuous function
$\varphi\colon A\to\R$
satisfying the growth condition
$\abs{\varphi(a)}\le C_\varphi(1+d(a,a_0)^p)$
for some constant
$C_\varphi>0$
and all
$a\in A$,
we have
\[
 \int_A\varphi\,d\mu_n\longrightarrow\int_A\varphi\,d\mu.
\]
\end{enumerate}
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:moment-convergence}]
To apply \NamedRef{Theorem}{thm:polish-convergence},
we use the Radon property to reduce the problem to a common separable subspace.
Let
$\MetricSpace{\widehat A}{\widehat d}$
be the metric completion of
$\MetricSpace{A}{d}$
and put
$\mathcal M=\set{\mu,\mu_0,\mu_1,\ldots}$.
For each
$\sigma\in\mathcal M$,
by the Radon property we can take compact sets
$K_{\sigma,j}\subset A$,
increasing in
$j\in\Nzero$,
such that
$\sigma(K_{\sigma,j})>1-2^{-(j+1)}$.
Put
\[
 C=\set{a_0}\cup\bigcup_{\sigma\in\mathcal M}\bigcup_{j\in\Nzero}K_{\sigma,j},
 \qquad S=\cl_{\widehat A}(C),\qquad b=\widehat d\restr_{S\times S}.
\]
The set
$C$
is
$\sigma$-compact.
Moreover,
every measure
$\sigma\in\mathcal M$
satisfies
$\sigma(C)\ge\sup_{j\in\Nzero}\sigma(K_{\sigma,j})=1$.
Thus
$\MetricSpace{S}{b}$
is complete and separable,
and
$C$
is a Borel subset of both
$A$
and
$S$.
Let
$i\colon C\to A$
and
$j\colon C\to S$
be the inclusions.
For each
$\sigma\in\mathcal M$
put
$\widetilde\sigma=j\Pushforward(\sigma\restr_C)$.

Let
$\sigma,\tau\in\mathcal M$.
Every coupling in either
$\Gamma(\sigma,\tau)$
or
$\Gamma(\widetilde\sigma,\widetilde\tau)$
assigns full measure to
$C\times C$
since both marginals assign full measure to
$C$.
Thus the maps
\[
 \pi\mapsto(j\times j)\Pushforward(\pi\restr_{C\times C}),\qquad
 \gamma\mapsto(i\times i)\Pushforward(\gamma\restr_{C\times C})
\]
are inverses of each other between these two sets of couplings.
Restriction to a Borel set and pushforward under a continuous map preserve the Radon property.
On
$C\times C$
we have
$d=b$.
Hence the cost is unchanged and
\[
 \WModel_p[d](\sigma,\tau)=\WModel_p[b](\widetilde\sigma,\widetilde\tau).
\]
This equality also holds for the exponent
$1$
and the bounded metrics
$\min\set{1,d}$
and
$\min\set{1,b}$.
By \NamedRef{Lemma}{lem:bounded-weak},
it follows that
$\mu_n$
converges weakly to
$\mu$
if and only if
$\widetilde\mu_n$
converges weakly to
$\widetilde\mu$.
Since
$a_0\in C$
and
$\sigma(C)=1$
for every
$\sigma\in\mathcal M$,
we have
\[
 \int_S b(y,a_0)^p\,d\widetilde\sigma(y)
 =\int_C d(a,a_0)^p\,d\sigma(a)
 =\int_A d(a,a_0)^p\,d\sigma(a).
\]
Applying \NamedRef{Theorem}{thm:polish-convergence} to
$\MetricSpace{S}{b}$,
we obtain the equivalence of \ref{item:moment-w} and \ref{item:moment-weak}.

To deduce \ref{item:moment-tests} from \ref{item:moment-weak},
we must take into account that a continuous function on
$A$
need not extend to
$S$.
For
$a\in A$
put
$r(a)=d(a,a_0)^p$.
Let
$\eps>0$.
Since the two metrics agree on
$C$
and all the measures are concentrated there,
the tail condition in \NamedRef{Theorem}{thm:polish-convergence} on
$\MetricSpace{S}{b}$
yields
$R_0>0$
and
$N\in\Nzero$
such that for every
$n\ge N$
we have
$\int_{\set{r>R_0}}r\,d\mu_n<\eps$.
For each
$\sigma\in\set{\mu}\cup\set{\mu_n\mid n<N}$,
the function
$r$
is integrable with respect to
$\sigma$.
Thus we may increase
$R_0$
so that the estimate also holds for these measures.
Hence
\begin{equation}\label{eq:moment-uniform-tail}
 \lim_{R\to\infty}\sup_{\sigma\in\mathcal M}
 \int_{\set{a\in A\mid d(a,a_0)^p>R}}d(a,a_0)^p\,d\sigma(a)=0.
\end{equation}
Fix
$\varphi$
and
$C_\varphi$
as in \ref{item:moment-tests}.
For
$R\ge1$,
let
$\chi_R\colon[0,\infty)\to[0,1]$
be the continuous function which is
$1$
on
$[0,R]$,
is
$0$
on
$[2R,\infty)$,
and is linear in between.
Define
$\varphi_R\colon A\to\R$
by
$\varphi_R(a)=\varphi(a)\chi_R(d(a,a_0)^p)$.
The function
$\varphi_R$
is bounded and continuous.
Since
$1+r(a)\le 2r(a)$
whenever
$r(a)>R$,
for each
$\sigma\in\mathcal M$
we have
\[
 \int_A\abs{\varphi-\varphi_R}\,d\sigma
 \le2C_\varphi\int_{\set{a\in A\mid d(a,a_0)^p>R}}d(a,a_0)^p\,d\sigma(a).
\]
For fixed
$R$,
weak convergence on
$A$
applies to
$\varphi_R$.
Thus
\[
 \limsup_{n\to\infty}\left|\int_A\varphi\,d\mu_n-\int_A\varphi\,d\mu\right|
 \le 2\sup_{\sigma\in\mathcal M}\int_A\abs{\varphi-\varphi_R}\,d\sigma.
\]
By \eqref{eq:moment-uniform-tail},
the right-hand side tends to
$0$
as
$R\to\infty$.
This proves \ref{item:moment-tests}.
Conversely,
applying \ref{item:moment-tests} to bounded continuous functions and to the function
$A\to[0,\infty)$,
$a\mapsto d(a,a_0)^p$,
we obtain \ref{item:moment-weak}.
\end{proof}

Lacker considers separable metric spaces in the definition of the Wasserstein metric (see \cite[arXiv v3, p.~4, immediately before (2.1)]{Lacker2015}).
In Appendix~A of the same paper,
he uses the following homeomorphism
$\MeasureMap_{p,d}$
to transfer results on the weak topology to Wasserstein spaces (see \cite[arXiv v3, p.~29, paragraph after Proposition~A.1]{Lacker2015}).
Here we take both measures and couplings to be Radon probability measures and prove the assertion for arbitrary metric spaces by writing down the inverse map.

\begin{theorem}\label{thm:weighted-w}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$a_0\in A$,
and let
$1\le p<\infty$.
Define the weight
$w\colon A\to[1,\infty)$
by
$w(a)=1+d(a,a_0)^p$
and write
$w^{-1}(a)=1/w(a)$.
Define the maps
\[
 \MeasureMap_{p,d}\colon \WModel_{p,d}(A)\to\ProbabilityMeasures(A),\qquad \InverseMeasureMap_{p,d}\colon\ProbabilityMeasures(A)\to \WModel_{p,d}(A)
\]
for
$\mu\in \WModel_{p,d}(A)$
and
$\nu\in\ProbabilityMeasures(A)$
by
\begin{equation}\label{eq:weighted-w}
\MeasureMap_{p,d}\mu=\frac{w\mu}{\int_Aw\,d\mu},
\qquad
\InverseMeasureMap_{p,d}\nu=\frac{w^{-1}\nu}{\int_Aw^{-1}\,d\nu}.
\end{equation}
Then
$\MeasureMap_{p,d}$
and
$\InverseMeasureMap_{p,d}$
are mutually inverse homeomorphisms fixing every Dirac measure.
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{thm:weighted-w}]
We first check that \eqref{eq:weighted-w} defines maps between the indicated spaces.
For a Radon probability measure
$\sigma$
and a nonnegative integrable density
$h\colon A\to[0,\infty)$,
the measure
$h\sigma$
is Radon (see \cite[Lemma~7.1.11]{Bogachev}).
Take
$\mu\in\WModel_{p,d}(A)$
and
$\nu\in\ProbabilityMeasures(A)$.
Put
$z_\mu=\int_Aw\,d\mu$
and
$b_\nu=\int_Aw^{-1}\,d\nu$.
The moment condition on
$\mu$
implies
$1\le z_\mu<\infty$.
Since
$0<w^{-1}\le1$
and
$\nu(A)=1$,
we have
$0<b_\nu\le1$.
Consequently,
$w\mu$
and
$w^{-1}\nu$
are finite Radon measures,
and both normalizations are Radon probability measures.
Moreover,
we have
\begin{equation}\label{eq:w-moment}
\begin{aligned}
 \int_A d(a,a_0)^p\,d(\InverseMeasureMap_{p,d}\nu)(a)
 &=\frac1{b_\nu}\int_A\frac{w(a)-1}{w(a)}\,d\nu(a)\\
 &=\frac{1-b_\nu}{b_\nu}=b_\nu^{-1}-1<\infty.
\end{aligned}
\end{equation}
Hence
$\InverseMeasureMap_{p,d}\nu\in \WModel_{p,d}(A)$.
Since
\[
 b_{\MeasureMap_{p,d}\mu}=z_\mu^{-1},\qquad
 z_{\InverseMeasureMap_{p,d}\nu}=b_\nu^{-1},
\]
we can compute the densities to obtain
\[
 \InverseMeasureMap_{p,d}\MeasureMap_{p,d}\mu
 =\frac{w^{-1}(w\mu/z_\mu)}{z_\mu^{-1}}=\mu,
 \qquad
 \MeasureMap_{p,d}\InverseMeasureMap_{p,d}\nu
 =\frac{w(w^{-1}\nu/b_\nu)}{b_\nu^{-1}}=\nu.
\]

We next prove continuity.
Let
$\set{\mu_n}_{n\in\Nzero}$
be a sequence in
$\WModel_{p,d}(A)$.
Assume that
$\WModel_p[d](\mu_n,\mu)\to0$
and fix a bounded continuous function
$\varphi\colon A\to\R$.
Since
$w\varphi$
satisfies
$\abs{w\varphi}\le\norm{\varphi}_\infty w$,
we may apply \NamedRef{Lemma}{lem:moment-convergence} to
$w\varphi$
and
$w$.
Thus
\[
 \int_A\varphi\,d(\MeasureMap_{p,d}\mu_n)
 =\frac{\int_Aw\varphi\,d\mu_n}{z_{\mu_n}}
 \longrightarrow\frac{\int_Aw\varphi\,d\mu}{z_\mu}
 =\int_A\varphi\,d(\MeasureMap_{p,d}\mu),
\]
and
$\MeasureMap_{p,d}\mu_n$
converges weakly to
$\MeasureMap_{p,d}\mu$.

Conversely,
let
$\set{\nu_n}_{n\in\Nzero}$
be a sequence in
$\ProbabilityMeasures(A)$
converging weakly to
$\nu$.
Fix a continuous function
$\varphi\colon A\to\R$
such that
$\abs{\varphi}\le C_\varphi w$
for some
$C_\varphi>0$.
Since
$w^{-1}$
and
$\varphi/w$
are bounded and continuous,
we have
$b_{\nu_n}\to b_\nu>0$
and
\[
 \int_A\varphi\,d(\InverseMeasureMap_{p,d}\nu_n)
 =\frac{\int_A(\varphi/w)\,d\nu_n}{b_{\nu_n}}
 \longrightarrow\frac{\int_A(\varphi/w)\,d\nu}{b_\nu}
 =\int_A\varphi\,d(\InverseMeasureMap_{p,d}\nu).
\]
By condition \ref{item:moment-tests} of \NamedRef{Lemma}{lem:moment-convergence},
we obtain
$\WModel_p[d](\InverseMeasureMap_{p,d}\nu_n,\InverseMeasureMap_{p,d}\nu)\to0$.
By \NamedRef{Theorem}{thm:radon-transport-metric} and \NamedRef{lemma}{lem:bounded-weak},
both spaces are metrizable.
For the weak topology we use the bounded compatible metric
$\min\set{1,d}$.
Hence both maps are continuous.
Finally,
for each
$a\in A$
we have
$w\DiracProbability_a=w(a)\DiracProbability_a$
and
$z_{\DiracProbability_a}=w(a)$.
Thus
$\MeasureMap_{p,d}\DiracProbability_a=\DiracProbability_a$.
The inverse map
$\InverseMeasureMap_{p,d}$
fixes the same points.
\end{proof}

The weak topology on
$\ProbabilityMeasures(A)$
allows us to compare two Wasserstein spaces over the same topological space.
\begin{theorem}[Main theorem]\label{cor:dirac-fixed-pairs}
Let
$A$
be a nonempty metrizable space and fix
$a_0\in A$.
Let
$d,e\in\yometsp{A}$
and
$1\le p,q<\infty$.
Then the composition
$\InverseMeasureMap_{q,e}\circ \MeasureMap_{p,d}\colon \WModel_{p,d}(A)\to \WModel_{q,e}(A)$
fixes every Dirac measure and defines a homeomorphism of pairs
\[
(\WModel_{p,d}(A),\DiracProbability_A(A))\cong(\WModel_{q,e}(A),\DiracProbability_A(A)).
\]
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{cor:dirac-fixed-pairs}]
The space
$\ProbabilityMeasures(A)$
with the weak topology is the same for both metrics.
Thus by \NamedRef{Theorem}{thm:weighted-w},
the map
$\InverseMeasureMap_{q,e}\circ \MeasureMap_{p,d}$
is a homeomorphism.
For each
$a\in A$
we have
\[
 (\InverseMeasureMap_{q,e}\circ \MeasureMap_{p,d})(\DiracProbability_a)
 =\InverseMeasureMap_{q,e}(\DiracProbability_a)=\DiracProbability_a.
\]
Thus the composition is the desired homeomorphism of pairs.
\end{proof}

\subsection{Closed embeddings and density}
To obtain necessary conditions for a space to be homeomorphic to a Hilbert space,
we use the two embeddings which send a point to the corresponding Dirac measure and constant function,
respectively.

\begin{lemma}\label{lem:closed-images}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space and let
$1\le p<\infty$.
Then
$\DiracProbability_A(A)$
is closed in
$\WModel_{p,d}(A)$.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:closed-images}]
Let
$\set{a_n}_{n\in\Nzero}$
be a sequence in
$A$
and let
$\mu\in\WModel_{p,d}(A)$.
Assume that
$\WModel_p[d](\DiracProbability_{a_n},\mu)\to0$.
Since the first coordinate of any coupling of
$\DiracProbability_{a_n}$
and
$\mu$
is almost surely equal to
$a_n$,
we have
\[
 \WModel_p[d](\DiracProbability_{a_n},\mu)^p
 =\int_A d(a_n,a)^p\,d\mu(a).
\]
Choose a strictly increasing sequence
$\set{n_k}_{k\in\Nzero}$
of indices such that for
$n=n_k$
the integral is at most
$2^{-(k+1)}$.
By Tonelli's theorem,
we have
\[
 \int_A\sum_{k=0}^\infty d(a_{n_k},a)^p\,d\mu(a)
 =\sum_{k=0}^\infty\int_A d(a_{n_k},a)^p\,d\mu(a)\le1.
\]
Thus for
$\mu$-almost
every
$a$
we have
$d(a_{n_k},a)\to0$.
Choose one such point
$a_*$.
Since the Dirac embedding is isometric,
we have
$\WModel_p[d](\DiracProbability_{a_{n_k}},\DiracProbability_{a_*})=d(a_{n_k},a_*)\to0$.
By the uniqueness of limits in a metric space,
we obtain
$\mu=\DiracProbability_{a_*}$.
Thus the image of the Dirac embedding is sequentially closed and hence closed.
\end{proof}

\begin{lemma}\label{lem:closed-constants}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$(Q,\lambda)$
be a probability space as in \NamedRef{Definition}{def:metric-models},
and let
$1\le p<\infty$.
Then
$c_A(A)$
is closed in
$\LModel^p_{\lambda,d}(Q,A)$.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:closed-constants}]
The set of constant functions is closed in
$M_\lambda(Q,A)$
with the topology of convergence in measure (see \cite[beginning of Section~5, p.~1313]{NiemiecMeasurable}).
For
$f,g\in\LModel^p_{\lambda,d}(Q,A)$
and
$\eps>0$,
we have
\[
 \lambda\set{q\in Q\mid d(f(q),g(q))>\eps}
 \le\eps^{-p}\LModel_p[d](f,g)^p.
\]
Thus the inclusion
$\LModel^p_{\lambda,d}(Q,A)\to M_\lambda(Q,A)$
is continuous.
The inverse image of the closed set of constants under this inclusion is
$c_A(A)$.
\end{proof}

To determine the dimension of the Hilbert space in the noncompact case,
we compute the density of the Wasserstein space.
\begin{lemma}\label{lem:model-density}
Let
$\MetricSpace{A}{d}$
be a metric space containing at least two points and let
$1\le p<\infty$.
Put
$\kappa_A=\max\set{\aleph_0,\dens A}$.
Then
$\dens \WModel_{p,d}(A)=\kappa_A$.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:model-density}]
Fix
$a_0\in A$
and choose a dense subset
$D\subset A$
containing
$a_0$
such that
$\Card(D)\le\kappa_A$.
Define a bounded metric
$\rho\colon A\times A\to[0,1]$
by
$\rho(a,b)=\min\set{1,d(a,b)}$.
The set of finitely supported probability measures is dense with respect to
$\yowasdis{\rho}$
in
$\ProbabilityMeasures(A)$
(see \cite[Remark~2.1]{IshikiExtensor}).
By \NamedRef{Lemma}{lem:bounded-weak},
this set is weakly dense in
$\ProbabilityMeasures(A)$.
For a positive integer
$r$
and a bounded continuous function
$h\colon A\to\R$,
consider
$(x_0,\ldots,x_{r-1},t)\in A^r\times\Delta^{r-1}$.
The integral of
$h$
against
$\sum_{j=0}^{r-1}t_j\DiracProbability_{x_j}$
is
$\sum_{j=0}^{r-1}t_j h(x_j)$,
which depends continuously on the points and coefficients.
Thus the family of such probability measures with points in
$D$
and rational coefficients is dense in
$\ProbabilityMeasures(A)$,
and its cardinality is at most
$\kappa_A$.
By the homeomorphism in \NamedRef{Theorem}{thm:weighted-w},
we obtain
$\dens \WModel_{p,d}(A)\le\kappa_A$.

For the reverse inequality,
we use the following relation between the density and the weight of a metrizable space
$Y$.
\[
 \dens Y\le\TopWeight(Y)\le\max\set{\aleph_0,\dens Y}.
\]
To see the first inequality,
choose a point from each nonempty member of a base.
The second follows from the fact that open balls with rational radii and centers in a dense set form a base.
Restricting a base to a subspace yields a base for the subspace.
The space
$\WModel_{p,d}(A)$
is infinite since,
for distinct
$a,b\in A$,
it contains the measures
$(1-t)\DiracProbability_a+t\DiracProbability_b$
for
$0\le t\le1$.
Hence its density is at least
$\aleph_0$
and coincides with its weight.
Since
$\DiracProbability_A$
is an isometric embedding,
we have
\[
 \dens A\le\TopWeight(A)\le\TopWeight(\WModel_{p,d}(A))
 =\dens\WModel_{p,d}(A).
\]
This proves the lower bound.
\end{proof}

We next use a formula for the weight of the topology of convergence in measure to compute the density with respect to the integral metric.
\begin{theorem}[{Niemiec \cite[Theorem~2.4, p.~1306]{NiemiecMeasurable}, the case of probability measures}]\label{thm:measure-density}
Let
$Q$
be a Polish space,
let
$\lambda$
be an atomless Borel probability measure on
$Q$,
and let
$Y$
be a metrizable space containing at least two points.
Then
\[
 \TopWeight(M_\lambda(Q,Y))=\max\set{\TopWeight(\lambda),\TopWeight(Y)}.
\]
\end{theorem}

\begin{lemma}\label{lem:function-density}
Let
$\MetricSpace{A}{d}$
be a metric space containing at least two points,
let
$Q$
be a Polish space,
and let
$1\le p<\infty$.
If
$\lambda$
is an atomless Borel probability measure on
$Q$,
then
$\dens \LModel^p_{\lambda,d}(Q,A)=\kappa_A$.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:function-density}]
We first prove that
$\TopWeight(\lambda)=\aleph_0$.
The algebra
$\mathcal D$
of sets generated by a countable base of
$Q$
is countable.
Let
$\mathcal E$
be the family of measurable sets
$E\subset Q$
such that
$\inf_{D\in\mathcal D}\lambda(E\mathbin{\triangle}D)=0$.
It is closed under complements and finite unions.
For any sequence
$\set{E_j}_{j\in\Nzero}$
in
$\mathcal E$,
put
$E=\bigcup_{j\in\Nzero}E_j$
and
$F_n=\bigcup_{j=0}^n E_j$.
Since
$\lambda(E\setminus F_n)\to0$
and
$F_n\in\mathcal E$,
we obtain
$E\in\mathcal E$.
Thus the family is a
$\sigma$-algebra
containing all Borel sets.
Since every set in the completion differs from a Borel set by a null set,
the measure algebra is separable.
On the other hand,
since
$\lambda$
is atomless,
for each
$t\in I$
we can take a measurable set
$E_t\subset Q$
such that
$\lambda(E_t)=t$
(see \cite[Lemma~2.2, p.~1306]{NiemiecMeasurable}).
Thus the measure algebra is infinite and has weight
$\aleph_0$.

By the argument concerning bases in the proof of \NamedRef{Lemma}{lem:model-density},
for every subspace
$Y\subset A$
we have
$\TopWeight(Y)\le\TopWeight(A)\le\kappa_A$.
If
$Y$
contains at least two points,
then by \NamedRef{Theorem}{thm:measure-density} we have
\[
 \dens M_\lambda(Q,Y)\le\TopWeight(M_\lambda(Q,Y))
 =\max\set{\aleph_0,\TopWeight(Y)}\le\kappa_A.
\]
If
$Y$
is a singleton,
the upper bound for its function space is clear.
Fix
$a_0\in A$.
For each
$n\in\Nzero$,
put
$A_n=\yoclosedball{a_0}{2^n}{d}$
and let
$d_n$
be the restriction of
$d$
to
$A_n$.
Since
$d_n$
is bounded,
by \NamedRef{Lemma}{lem:measure-topology} the space
$\LModel^p_{\lambda,d_n}(Q,A_n)$
coincides with
$M_\lambda(Q,A_n)$
endowed with the topology of convergence in measure.
Thus its density is at most
$\kappa_A$.
Fix a representative of
$f\in\LModel^p_{\lambda,d}(Q,A)$.
For each
$n\in\Nzero$,
define
$f_n\colon Q\to A_n$
as follows.
For
$q\in Q$
put
$f_n(q)=f(q)$
if
$f(q)\in A_n$
and
$f_n(q)=a_0$
otherwise.
The map
$f_n$
is measurable since
$A_n$
is closed.
By integrability we have
\[
 \LModel_p[d](f,f_n)^p
 =\int_{\set{q\in Q\mid d(f(q),a_0)>2^n}}d(f(q),a_0)^p\,d\lambda(q)\longrightarrow0.
\]
For each
$\LModel^p_{\lambda,d_n}(Q,A_n)$,
take a dense subset of cardinality at most
$\kappa_A$.
Taking the countable union of these sets and regarding their elements as equivalence classes of
$A$-valued
functions,
we obtain
$\dens\LModel^p_{\lambda,d}(Q,A)\le\kappa_A$.

Conversely,
take distinct
$a,b\in A$.
Consider the functions which take the value
$b$
on
$E_t$
and
$a$
elsewhere.
Distinct values of
$t$
yield distinct equivalence classes.
Thus the function space is infinite and its density is at least
$\aleph_0$.
Since the constant embedding
$c_A$
preserves distances,
the argument in the proof of \NamedRef{Lemma}{lem:model-density} shows that the density is also at least
$\dens A$.
\end{proof}

\subsection{Main Theorems~\ref*{cor:w-infinite-compact}--\ref*{thm:w-recognition} on the topological types of Wasserstein spaces}
By \NamedRef{Theorem}{thm:weighted-w},
we can apply the criteria for spaces of measures with the weak topology.
We first consider compact target spaces.

\begin{theorem}[Main theorem]\label{cor:w-infinite-compact}
Let
$\MetricSpace{A}{d}$
be an infinite compact metric space and let
$1\le p<\infty$.
Then
$\WModel_{p,d}(A)\cong\Qcube$.
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{cor:w-infinite-compact}]
By \NamedRef{Theorem}{thm:weighted-w},
the Wasserstein space is homeomorphic to
$\ProbabilityMeasures(A)$.
By \NamedRef{Theorem}{thm:radon-compact},
the latter space is homeomorphic to
$\Qcube$.
\end{proof}

\begin{theorem}[Main theorem]\label{cor:w-finite}
Let
$\MetricSpace{A}{d}$
be a metric space consisting of
$r$
points,
where
$r\ge1$,
and let
$1\le p<\infty$.
Then
$\WModel_{p,d}(A)$
is homeomorphic to the
$(r-1)$-dimensional
simplex.
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{cor:w-finite}]
Compose the homeomorphism in \NamedRef{Theorem}{thm:weighted-w} with the coordinate map in \NamedRef{Lemma}{lem:radon-finite}.
\end{proof}

For the two-point space
$A=\set{a,b}$
in the introduction,
let
$d(a,b)=1$.
For
$t\in[0,1]$
put
$\mu_t=(1-t)\DiracProbability_a+t\DiracProbability_b$.
By the formula of Gehér,
Titkos,
and Virosztek for the discrete metric (see \cite[arXiv v2, Proposition~1, Eq.~(4), p.~4]{GeherTitkosVirosztek2019}),
for
$s,t\in[0,1]$
we have
\[
 \WModel_p[d](\mu_s,\mu_t)^p=1-\min\set{1-s,1-t}-\min\set{s,t}=\abs{s-t}.
\]
Thus for every exponent
$p$
the same coordinate map
$\mu_t\mapsto t$
is a homeomorphism onto the closed interval.

We now use the closed copy of
$A$
and the density of the Wasserstein space to prove the necessity of the conditions in the noncompact case.
\begin{theorem}[Main theorem]\label{thm:w-recognition}
Let
$A$
be a nonempty metrizable space,
let
$\kappa$
be an infinite cardinal,
and let
$d\in\yometsp{A}$
and
$1\le p<\infty$.
Then
$\WModel_{p,d}(A)\cong\HilbertSpace{\kappa}$
if and only if
$A$
is noncompact and completely metrizable and
$\dens A=\kappa$.
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{thm:w-recognition}]
Assume that
$A$
is noncompact and completely metrizable and that
$\dens A=\kappa$.
Choose a complete compatible metric
$b$
on
$A$.
Apply the theorem of Banakh and Radul (\NamedRef{Theorem}{thm:radon-recognition}) to
$\MetricSpace{A}{b}$.
Since the Radon property and the weak topology depend only on the topology of
$A$,
the space
$\ProbabilityMeasures(A)$
obtained here is precisely the target space in \NamedRef{Theorem}{thm:weighted-w} for the original metric
$d$.
Thus
\[
 \WModel_{p,d}(A)\xrightarrow[\cong]{\MeasureMap_{p,d}}\ProbabilityMeasures(A)\cong\HilbertSpace{\kappa}.
\]

Conversely,
assume that there exists a homeomorphism
$H\colon \WModel_{p,d}(A)\to\HilbertSpace{\kappa}$.
By \NamedRef{Lemma}{lem:closed-images},
the set
$H(\DiracProbability_A(A))$
is closed in the Hilbert space.
Thus the restriction of the norm metric to this set is complete.
It follows that the map
\[
 e\colon A\times A\to[0,\infty),\qquad e(a,b)=\norm{H(\DiracProbability_a)-H(\DiracProbability_b)}
\]
is a complete compatible metric on
$A$.
Hence
$A$
is completely metrizable.
We show that
$A$
is noncompact.
For the sake of contradiction,
suppose that
$A$
is compact.
Then by \NamedRef{Theorems}{cor:w-infinite-compact} and \ref{cor:w-finite},
the space
$\WModel_{p,d}(A)$
is also compact.
However,
$\HilbertSpace{\kappa}$
contains a sequence of unit vectors with pairwise distances
$\sqrt2$
and is therefore noncompact.
Hence
$A$
is noncompact.
A finite subset of
$A$
is closed and compact,
so it cannot be dense in the noncompact space
$A$.
Thus
$\dens A\ge\aleph_0$.
By \NamedRef{Lemma}{lem:model-density} and the invariance of density under homeomorphisms,
we obtain
\[
 \dens A=\dens \WModel_{p,d}(A)=\dens\HilbertSpace{\kappa}=\kappa.\qedhere
\]
\end{proof}
\section{Time changes and topological types of metric-valued \texorpdfstring{$\LModel^p$}{L\unichar{7510}} spaces}\label{sec:measurable}
In this section we study the topological type of metric-valued
$\LModel^p$
spaces by means of a time change.
Fix a nonempty metric space
$\MetricSpace{A}{d}$,
a point
$a_0\in A$,
and an exponent
$1\le p<\infty$.
Let
$I=[0,1]$
and let
$m$
be Lebesgue probability measure.
For spaces over
$(I,m)$
we omit the subscript indicating the measure.
For
$a\in A$
put
$w(a)=1+d(a,a_0)^p$.
We realize the map
$\MeasureMap_{p,d}$
of \NamedRef{Theorem}{thm:weighted-w} by changing the time parameter of a function.
For
$f\in\LModel^p_d(I,A)$
and a Borel set
$D\subset A$,
the time spent by
$f$
in
$D$
is
$m(f^{-1}(D))$.
After normalization the corresponding mass is
\[
 \frac{\int_{f^{-1}(D)}w(f(t))\,dm(t)}{\int_I w(f(t))\,dm(t)}.
\]
Thus for each
$t\in I$
we integrate the weight up to time
$t$
and divide by its integral over
$I$.

\subsection{Strongly measurable maps and pushforward measures}
To compare pushforward measures before and after the time change,
we first show that the measurable maps under consideration on the unit interval induce Radon probability measures.
We begin with an arbitrary probability space so that we can also treat nonseparable spaces later.

\begin{definition}\label{def:strong-probability-model}
Let
$(P,\mathcal F,\lambda)$
be a probability space and let
$A$
be a nonempty metrizable space.
We use the completion of
$\lambda$
and identify maps which coincide almost everywhere.
A map
$f\colon P\to A$
is said to be \emph{strongly measurable} if it is the almost everywhere limit of a sequence of measurable maps with finite ranges.
We denote by
$M_\lambda(P,A)$
the space of equivalence classes of strongly measurable maps endowed with the topology of convergence in measure.
Let
$d\in\yometsp{A}$,
$a_0\in A$,
and
$1\le p<\infty$.
We denote by
$\LModel^p_{\lambda,d}(P,A)$
the set of all
$f\in M_\lambda(P,A)$
satisfying
$\int_P d(f(x),a_0)^p\,d\lambda(x)<\infty$.
For
$f,g\in\LModel^p_{\lambda,d}(P,A)$
we define the integral metric by
$\LModel_p[d](f,g)=\bigl(\int_P d(f(x),g(x))^p\,d\lambda(x)\bigr)^{1/p}$.
For
$f\in M_\lambda(P,A)$,
the \emph{essential range}
$\essran f$
is the set of all points
$a\in A$
such that for every open neighborhood
$U$
of the point we have
$\lambda(f^{-1}(U))>0$.
As before,
$Q$
denotes a Polish space,
and we use
$P$
for an arbitrary probability space.
\end{definition}

\begin{lemma}\label{lem:essential-range}
Let
$(P,\mathcal F,\lambda)$
be a probability space and let
$A$
be a nonempty metrizable space.
If
$f\colon P\to A$
is strongly measurable,
then
$\essran f$
is a closed separable set in which
$f$
takes its values almost everywhere.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:essential-range}]
Choose measurable maps
$f_n\colon P\to A$
with finite ranges which converge to
$f$
almost everywhere.
Put
$S=\cl_A\bigl(\bigcup_{n\in\Nzero}f_n(P)\bigr)$.
Then
$S$
is closed and separable,
and
$f$
takes its values in
$S$
almost everywhere.
Take a countable base
$\mathcal U$
of
$S$
and put
\[
 N=\bigcup\set{U\in\mathcal U\mid\lambda(f^{-1}(U))=0}.
\]
Since
$S$
is closed and
$\lambda(f^{-1}(S))=1$,
we have
$\essran f\subset S$.
Every relatively open subset of
$S$
is the intersection of an open subset of
$A$
with
$S$.
Thus a point
$a\in S$
fails to belong to
$\essran f$
if and only if
$a\in N$.
Hence
$\essran f=S\setminus N$
is closed and separable.
Since
$f^{-1}(N)$
is a countable union of null sets,
we have
$\lambda(f^{-1}(\essran f))=1$.
\end{proof}

To find a countable union of compact sets carrying the pushforward measure,
we use Lusin's theorem on the domain.
\begin{theorem}[{Lusin's theorem, Bogachev \cite[Theorem~7.1.13]{Bogachev}}]\label{thm:lusin-radon}
Let
$P$
be a compact Hausdorff space,
let
$\lambda$
be the completion of a Radon probability measure on it,
and let
$\MetricSpace{B}{b}$
be a complete separable metric space.
If
$f\colon P\to B$
is measurable,
then for every
$\eps>0$
there exists a compact set
$K\subset P$
such that
$\lambda(P\setminus K)<\eps$
and
$f\restr_K$
is continuous.
\end{theorem}

We apply this theorem with the completion of the essential range as the target.
\begin{lemma}\label{lem:strong-radon-host}
Let
$P$
be a compact Hausdorff space,
let
$\lambda$
be the completion of a Radon probability measure on it,
and let
$A$
be a nonempty metrizable space.
If
$f\colon P\to A$
is strongly measurable,
then the pushforward measure
$f\Pushforward\lambda$
is a Radon probability measure on
$A$
such that for some
$\sigma$-compact
set
$K\subset A$
we have
$(f\Pushforward\lambda)(K)=1$.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:strong-radon-host}]
Put
$S=\essran f$.
By \NamedRef{Lemma}{lem:essential-range},
the set
$S$
is closed and separable and
$\lambda(f^{-1}(S))=1$.
Redefine
$f$
on a null set to take a fixed value in
$S$.
On
$S$
choose a compatible metric
$b$,
and denote the metric completion of
$\MetricSpace{S}{b}$
by
$\MetricSpace{\widehat S}{\widehat b}$.
Since
$\widehat S$
is complete and separable,
we may regard
$f$
as a measurable map with values in
$\widehat S$
and apply \NamedRef{Theorem}{thm:lusin-radon}.
For each
$n\in\Nzero$
take a compact set
$C_n\subset P$
such that
$\lambda(P\setminus C_n)<2^{-(n+1)}$
and
$f\restr_{C_n}$
is continuous.
The values of
$f$
belong to
$S$,
and the topologies on
$S$
induced by
$\widehat S$
and by
$A$
coincide.
Hence
$f(C_n)$
is compact in
$A$.
Thus
$K=\bigcup_{n\in\Nzero}f(C_n)$
has full measure.
For any Borel set
$H\subset A$
and any
$\eps>0$,
take
$n$
such that
$\lambda(P\setminus C_n)<\eps/2$.
Since
$C_n\cap f^{-1}(H)$
is a Borel subset of
$C_n$,
it contains a compact set
$D$
such that
$\lambda(D)>\lambda(C_n\cap f^{-1}(H))-\eps/2$.
Then
$f(D)$
is a compact subset of
$H$
and
\[
 (f\Pushforward\lambda)(f(D))\ge\lambda(D)>(f\Pushforward\lambda)(H)-\eps.
\]
Hence
$f\Pushforward\lambda$
is Radon.
\end{proof}

Sturm described the relation between pointwise convergence of measurable maps with finite ranges and separability of the range of a measurable map (see \cite[author's version, end of Section~1, p.~4]{Sturm2003}).
Since we allow changes on a null set,
we use the following formulation in terms of essentially separably valued maps.

\begin{lemma}\label{lem:strong-separable}
Let
$(P,\mathcal F,\lambda)$
be a probability space,
let
$\MetricSpace{A}{d}$
be a nonempty metric space,
and let
$f\colon P\to A$
be a measurable map.
Then
$f$
is strongly measurable if and only if it is essentially separably valued.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:strong-separable}]
Necessity follows from \NamedRef{Lemma}{lem:essential-range}.
Conversely,
after changing the values on a null set,
we may assume that the range
$f(P)$
is separable.
Take a dense sequence
$\set{x_j}_{j\in\Nzero}$
in this range.
For
$n,j\in\Nzero$
put
$E_{n,j}=f^{-1}(\yoopenball{x_j}{2^{-n}}{d})$.
Fix
$n\in\Nzero$.
Since
$\bigcup_{j\in\Nzero}E_{n,j}=P$,
we can choose
$N_n\in\Nzero$
such that
$\lambda(P\setminus\bigcup_{j=0}^{N_n}E_{n,j})<2^{-(n+1)}$.
For each
$n\in\Nzero$,
define the measurable map
$f_n\colon P\to A$
with finite range by the following rule for
$x\in P$.
\[
 f_n(x)=
 \begin{cases}
 x_j & \text{if $0\le j\le N_n$ and $x\in E_{n,j}\setminus\bigcup_{0\le k<j}E_{n,k}$,}\\
 x_0 & \text{otherwise}.
 \end{cases}
\]
Since
$\sum_{n\in\Nzero}2^{-(n+1)}<\infty$,
the Borel--Cantelli lemma implies that for almost every
$x$
and all sufficiently large
$n$
we have
$d(f_n(x),f(x))<2^{-n}$.
Hence
$f$
is strongly measurable.
\end{proof}

On the unit interval
$I$,
we can express the moment condition on a function in terms of its pushforward measure.

\begin{lemma}\label{lem:law-moment}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$a_0\in A$,
and let
$1\le p<\infty$.
Then for each
$h\in M(I,A)$
the pushforward measure
$\Law(h)=h\Pushforward m$
is a Radon probability measure and
\[
 \int_A d(a,a_0)^p\,d\Law(h)(a)=\int_I d(h(t),a_0)^p\,dm(t).
\]
In particular,
$\Law(h)\in\WModel_{p,d}(A)$
if and only if
$h\in\LModel^p_d(I,A)$.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:law-moment}]
By \NamedRef{Lemma}{lem:strong-separable},
the function
$h$
is strongly measurable.
Since
$m$
is the completion of a Radon probability measure on a compact interval,
\NamedRef{Lemma}{lem:strong-radon-host} implies that
$\Law(h)$
is Radon.
Applying the integration formula for the pushforward measure to the nonnegative continuous function
$a\mapsto d(a,a_0)^p$,
we obtain the asserted equality even when both sides are infinite.
\end{proof}

\subsection{Time changes and convergence in measure}
When we apply a time change to a sequence of functions,
both the function and the time parameter vary.
We use the derivatives of the time changes to estimate the measures of the images of sets of small measure.

For a probability space
$(S,\Sigma,\theta)$,
we denote by
$\LModel^1(S,\theta)$
the space of integrable real-valued functions.
A family
$\mathcal F\subset \LModel^1(S,\theta)$
is said to be \emph{uniformly integrable} if
\[
 \lim_{R\to\infty}\sup_{u\in\mathcal F}
 \int_{\set{x\in S\mid\abs{u(x)}>R}}\abs{u(x)}\,d\theta(x)=0.
\]
We shall use the following two consequences of uniform integrability.
\begin{lemma}[{Bogachev \cite[Proposition~4.5.3]{BogachevI}}]\label{lem:uniform-integrability}
Let
$(S,\Sigma,\theta)$
be a probability space and let
$\mathcal F\subset \LModel^1(S,\theta)$
be a uniformly integrable family of real-valued functions.
Then for every
$\eps>0$
there exists
$\delta>0$
such that if a measurable set
$E\in\Sigma$
satisfies
$\theta(E)<\delta$,
then for all
$u\in\mathcal F$
we have
$\int_E\abs{u}\,d\theta<\eps$.
\end{lemma}

\begin{lemma}[{Lebesgue--Vitali convergence theorem, see Bogachev \cite[Theorem~4.5.4]{BogachevI}}]\label{lem:vitali}
Let
$(S,\Sigma,\theta)$
be a probability space and let a sequence
$\set{u_n}_{n\in\Nzero}$
in
$\LModel^1(S,\theta)$
converge in measure to a measurable function
$u\colon S\to\R$.
Then the sequence is uniformly integrable if and only if
$u\in\LModel^1(S,\theta)$
and
$\int_S\abs{u_n-u}\,d\theta\to0$.
\end{lemma}

For an absolutely continuous map
$H\colon I\to I$,
we denote its almost everywhere defined derivative by
$\TimeDerivative{H}$.
We shall apply the following lemma to the time change and to its inverse.

\begin{lemma}\label{lem:clock-composition}
Let
$B$
be a Polish space and let
$H_n,H\colon I\to I$
be strictly increasing absolutely continuous homeomorphisms whose derivatives are positive almost everywhere.
Let
$k_n,k\colon I\to B$
be measurable maps.
If
$H_n\to H$
uniformly,
the family
$\set{\TimeDerivative{H_n}}_{n\in\Nzero}\cup\set{\TimeDerivative{H}}$
is uniformly integrable,
and
$k_n$
converges in measure to
$k$,
then
\[
k_n\circ H_n^{-1}\to k\circ H^{-1}
\quad\text{in measure}.
\]
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:clock-composition}]
Choose a complete compatible metric
$b$
on
$B$.
The maps
$H_n$
and
$H$
send Borel sets to Borel sets since they are homeomorphisms,
and null sets to null sets since they are absolutely continuous.
Thus they send Lebesgue measurable sets to Lebesgue measurable sets.
It follows that
$k_n\circ H_n^{-1}$
and
$k\circ H^{-1}$
are measurable.
Changing the representatives of
$k_n,k$
on null sets leaves the compositions unchanged almost everywhere.
We first fix
$k$
and prove that
$k\circ H_n^{-1}$
converges in measure to
$k\circ H^{-1}$.
Put
$\alpha_n=\sup_{t\in I}\abs{H_n(t)-H(t)}$.
For every
$s\in I$
we have
\[
 \abs{H(H_n^{-1}(s))-s}
 =\abs{H(H_n^{-1}(s))-H_n(H_n^{-1}(s))}\le\alpha_n.
\]
Since
$H^{-1}$
is uniformly continuous on the compact interval,
it follows from
$\alpha_n\to0$
that
$\sup_{s\in I}\abs{H_n^{-1}(s)-H^{-1}(s)}\to0$.

Fix
$\eps>0$
and
$\eta>0$.
Since the derivatives
$\TimeDerivative{H_n},\TimeDerivative{H}$
form a uniformly integrable family,
we can apply \NamedRef{Lemma}{lem:uniform-integrability} with
$\eta/2$
to obtain
$\delta>0$
such that for every Lebesgue measurable set
$E\subset I$
with
$m(E)<\delta$
we have
\[
 \sup_{n\in\Nzero}\int_E\TimeDerivative{H_n}(t)\,dm(t)<\eta,
 \qquad\int_E\TimeDerivative{H}(t)\,dm(t)<\eta.
\]
Apply \NamedRef{Theorem}{thm:lusin-radon} with
$P=I$
and
$f=k$.
We obtain a compact set
$K\subset I$
such that
$m(I\setminus K)<\delta$
and
$k\restr_K$
is continuous.
Since
$k\restr_K$
is uniformly continuous,
for all sufficiently large
$n$
and every
$s\in I$
we have
\[
 H_n^{-1}(s),H^{-1}(s)\in K
 \quad\Longrightarrow\quad
 b(k(H_n^{-1}(s)),k(H^{-1}(s)))<\eps.
\]
Thus the set on which this distance is at least
$\eps$
is contained in
$H_n(I\setminus K)\cup H(I\setminus K)$.
By the change of variables formula for absolutely continuous monotone maps,
we obtain
\begin{align*}
 &m\set{s\in I\mid b(k(H_n^{-1}(s)),k(H^{-1}(s)))\ge\eps}\\
 &\qquad\le\int_{I\setminus K}\TimeDerivative{H_n}(t)\,dm(t)
             +\int_{I\setminus K}\TimeDerivative{H}(t)\,dm(t)<2\eta.
\end{align*}
Since
$\eta>0$
is arbitrary,
$k\circ H_n^{-1}$
converges in measure to
$k\circ H^{-1}$.

For each
$n\in\Nzero$
put
$E_n=\set{t\in I\mid b(k_n(t),k(t))\ge\eps}$.
Since
$m(E_n)\to0$,
it follows from \NamedRef{Lemma}{lem:uniform-integrability} that
\begin{align*}
 &m\set{s\in I\mid b(k_n(H_n^{-1}(s)),k(H_n^{-1}(s)))\ge\eps}\\
 &\qquad=m(H_n(E_n))=\int_{E_n}\TimeDerivative{H_n}(t)\,dm(t)\longrightarrow0.
\end{align*}
Thus
$k_n\circ H_n^{-1}$
and
$k\circ H_n^{-1}$
differ by less than
$\eps$
outside a set of measure tending to zero.
The same estimate holds for
$k\circ H_n^{-1}$
and
$k\circ H^{-1}$.
Outside the union of the two exceptional sets,
the triangle inequality bounds the distance between
$k_n\circ H_n^{-1}$
and
$k\circ H^{-1}$
by
$2\eps$.
This proves the desired convergence in measure.
\end{proof}

\subsection{Main Theorem~\ref*{thm:time-change} on time changes and pushforward measures}\label{subsec:time-change}
By \NamedRef{Lemma}{lem:law-moment},
the map
$\Law\colon M(I,A)\to\ProbabilityMeasures(A)$
assigning to a function its pushforward measure is well defined.
When we restrict
$\Law$
to
$\LModel^p_d(I,A)$,
we take
$\WModel_{p,d}(A)$
as its target.

Blackwell and Dubins considered the problem of realizing all probability measures on a Polish space by random variables defined on a common probability space (see \cite[Theorem, p.~691]{BlackwellDubins1983}).
Jakubowski pointed out a gap in their construction (see \cite[abstract]{Jakubowski2025}).
For an arbitrary metric space
$\MetricSpace{A}{d}$
we can apply the Skorokhod representation of Bogachev and Kolesnikov (see \cite[Russian original, Corollary~3.1, p.~19]{BogachevKolesnikov2002}).
For each
$\mu\in\ProbabilityMeasures(A)$
we can choose a Borel map
$\xi_\mu\colon I\to A$
satisfying
$(\xi_\mu)\Pushforward m=\mu$.
The maps can be chosen simultaneously so that whenever a sequence
$\set{\mu_n}_{n\in\Nzero}$
converges weakly to
$\mu$,
for almost every
$t\in I$
we have
$\xi_{\mu_n}(t)\to\xi_\mu(t)$
(see \cite[Definition~1.1 and the passage immediately following it, p.~203]{BanakhBogachevKolesnikov2001}).

Since
$I$
is Polish and
$\xi_\mu$
is Borel,
its range is separable.
Thus the map assigning to
$\mu$
the class of
$\xi_\mu$
is a right inverse of
$\Law$.
It selects just one class from each fiber of
$\Law$.
In the next theorem we realize the normalization
$\MeasureMap_{p,d}$
in \eqref{eq:weighted-w} and its inverse
$\InverseMeasureMap_{p,d}$
by time changes preserving the order in which each function takes its values.

\begin{theorem}[Main theorem]\label{thm:time-change}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$a_0\in A$
and
$1\le p<\infty$,
and define
$w\colon A\to[1,\infty)$
by
$w(a)=1+d(a,a_0)^p$.
Then there exist mutually inverse homeomorphisms
\[
 \ClockMap_{p,d}\colon\LModel^p_d(I,A)\to M(I,A),\qquad
 \InverseClockMap_{p,d}\colon M(I,A)\to\LModel^p_d(I,A)
\]
which fix every constant function,
preserve the set of equivalence classes of functions with finite range,
and satisfy the following identities for every
$f\in\LModel^p_d(I,A)$
and
$g\in M(I,A)$.
\begin{equation}\label{eq:clock-law}
 \Law(\ClockMap_{p,d}f)=\MeasureMap_{p,d}(\Law(f)),\qquad
 \Law(\InverseClockMap_{p,d}g)=\InverseMeasureMap_{p,d}(\Law(g)).
\end{equation}
To describe these homeomorphisms,
fix representatives of
$f\in\LModel^p_d(I,A)$
and
$g\in M(I,A)$.
For
$t\in I$
put
\begin{align}
z_f&=\int_Iw(f(u))\,dm(u),
&F_f(t)&=z_f^{-1}\int_0^tw(f(u))\,dm(u),
\label{eq:forward-clock}\\
b_g&=\int_Iw(g(u))^{-1}\,dm(u),
&G_g(t)&=b_g^{-1}\int_0^tw(g(u))^{-1}\,dm(u).
\label{eq:inverse-clock}
\end{align}
Then these homeomorphisms are defined by
\begin{equation}\label{eq:time-change}
 \ClockMap_{p,d}f=f\circ F_f^{-1},\qquad
 \InverseClockMap_{p,d}g=g\circ G_g^{-1}.
\end{equation}
\end{theorem}

In the \hyperref[subsec:proof-time-change]{next subsection} we first compute the pushforward measures after the time changes.

\subsection{Proof of Theorem~\ref*{thm:time-change}}\label{subsec:proof-time-change}
The inverse time change must produce a function of finite moment even when the original moment is infinite.
We shall compute the new moment and use the formula again to prove continuity.

\begin{proof}[Proof of \NamedRef{Theorem}{thm:time-change}]
We first show that \eqref{eq:time-change} defines maps on equivalence classes.
Take
$f\in\LModel^p_d(I,A)$
and
$g\in M(I,A)$
and choose representatives with separable ranges.
The moment condition on
$f$
implies
$1\le z_f<\infty$,
and
$0<w^{-1}\le1$
implies
$0<b_g\le1$.
By \eqref{eq:forward-clock} and \eqref{eq:inverse-clock},
$F_f$
and
$G_g$
are absolutely continuous,
fix both endpoints,
and satisfy for almost every
$t\in I$
\[
 \TimeDerivative{F_f}(t)=\frac{w(f(t))}{z_f}>0,\qquad
 \TimeDerivative{G_g}(t)=\frac{1}{b_g w(g(t))}>0.
\]
Thus both maps are strictly increasing homeomorphisms of
$I$.
For each
$H\in\set{F_f,G_g}$
and every Lebesgue measurable set
$E\subset I$
we have
\[
 m(H(E))=\int_E \TimeDerivative{H}(t)\,dm(t).
\]
Indeed,
for Borel sets this follows from the change of variables formula.
Since
$H$
is absolutely continuous,
it maps null sets to null sets,
and hence the equality holds for the completed measure as well.
For a Borel set
$N$
with
$m(N)=0$,
we have
$\int_{H^{-1}(N)}\TimeDerivative{H}\,dm=0$.
Since
$\TimeDerivative{H}>0$
almost everywhere,
we obtain
$m(H^{-1}(N))=0$.
Thus the inverse image of a Lebesgue measurable set under either of the maps
$H,H^{-1}$
is Lebesgue measurable.
Changing the representatives on null sets leaves
$F_f,G_g$
unchanged at every point and changes the compositions only on null sets.
Since neither composition changes the range of the representative,
each preserves both separability and finiteness of the range.
For constant functions the maps
$F_f,G_g$
are the identity.

We next compute the pushforward measures.
For any Borel set
$D\subset A$
we have
\[
 \Law(\ClockMap_{p,d}f)(D)
 =m(F_f(f^{-1}(D)))
 =\frac{1}{z_f}\int_{f^{-1}(D)}w(f(t))\,dm(t)
 =\frac{\int_D w\,d\Law(f)}{\int_A w\,d\Law(f)}.
\]
By a change of variables using
$G_g$,
we also obtain
\begin{align*}
 \Law(\InverseClockMap_{p,d}g)(D)
 &=m(G_g(g^{-1}(D)))\\
 &=\frac{1}{b_g}\int_{g^{-1}(D)}w(g(t))^{-1}\,dm(t)
 =\frac{\int_D w^{-1}\,d\Law(g)}{\int_A w^{-1}\,d\Law(g)}.
\end{align*}
This proves both identities in \eqref{eq:clock-law}.

Using the substitution
$s=G_g(t)$
in the moment integral,
we obtain
\begin{equation}\label{eq:clock-moment}
\begin{aligned}
\int_I d((\InverseClockMap_{p,d}g)(s),a_0)^p\,dm(s)
 &=\frac1{b_g}\int_I\frac{d(g(t),a_0)^p}{w(g(t))}\,dm(t)\\
 &=\frac1{b_g}\int_I\left(1-\frac1{w(g(t))}\right)\,dm(t)
 =b_g^{-1}-1.
\end{aligned}
\end{equation}
Hence
$\InverseClockMap_{p,d}g\in\LModel^p_d(I,A)$.

We show that the two time changes cancel each other.
For
$s\in I$,
the substitution
$u=F_f(t)$
yields
\[
 \int_0^s w((\ClockMap_{p,d}f)(u))^{-1}\,dm(u)
 =z_f^{-1}\int_0^{F_f^{-1}(s)}
 \frac{w(f(t))}{w(f(t))}\,dm(t)
 =z_f^{-1}F_f^{-1}(s).
\]
Taking
$s=1$
we obtain
$b_{\ClockMap_{p,d}f}=z_f^{-1}$.
Dividing the integral by this constant,
we obtain
$G_{\ClockMap_{p,d}f}=F_f^{-1}$.
Conversely,
by \eqref{eq:clock-moment} we have
$z_{\InverseClockMap_{p,d}g}=b_g^{-1}$.
For each
$s\in I$,
the substitution
$u=G_g(t)$
yields
\[
 \int_0^s w((\InverseClockMap_{p,d}g)(u))\,dm(u)
 =b_g^{-1}\int_0^{G_g^{-1}(s)}
 \frac{w(g(t))}{w(g(t))}\,dm(t)
 =b_g^{-1}G_g^{-1}(s).
\]
Dividing both sides by
$b_g^{-1}$,
we obtain
$F_{\InverseClockMap_{p,d}g}=G_g^{-1}$.
Thus as equivalence classes we have
\begin{align*}
 \InverseClockMap_{p,d}(\ClockMap_{p,d}f)
 &=(f\circ F_f^{-1})\circ(G_{\ClockMap_{p,d}f})^{-1}
   =f\circ F_f^{-1}\circ F_f=f,\\
 \ClockMap_{p,d}(\InverseClockMap_{p,d}g)
 &=(g\circ G_g^{-1})\circ(F_{\InverseClockMap_{p,d}g})^{-1}
   =g\circ G_g^{-1}\circ G_g=g.
\end{align*}
Hence the two maps are inverses of each other.

It remains to prove continuity in both directions.
Since both spaces are metrizable,
it suffices to consider convergent sequences.
We first assume that
$\MetricSpace{A}{d}$
is complete and separable.
Let
$\set{f_n}_{n\in\Nzero}$
be a sequence in
$\LModel^p_d(I,A)$
such that
$\LModel_p[d](f_n,f)\to0$.
For
$t\in I$
put
$u_n(t)=d(f_n(t),a_0)$
and
$u(t)=d(f(t),a_0)$.
We use the scalar norms on
$(I,m)$.
By the triangle inequality,
$\norm{u_n-u}_p\le\LModel_p[d](f_n,f)\to0$.
If
$p>1$,
then for all
$x,y\ge0$
we have
\[
 \abs{x^p-y^p}\le p\abs{x-y}(x+y)^{p-1}.
\]
Applying Hölder's inequality with exponents
$p$
and
$p/(p-1)$,
we obtain
\[
 \norm{u_n^p-u^p}_1
 \le p\norm{u_n-u}_p\bigl(\norm{u_n}_p+\norm{u}_p\bigr)^{p-1}\longrightarrow0.
\]
Here
$\set{\norm{u_n}_p}_{n\in\Nzero}$
is bounded.
For
$p=1$
the convergence follows from the triangle inequality alone.
Thus
$w\circ f_n\to w\circ f$
in
$\LModel^1(I,m)$
and
$z_{f_n}\to z_f\ge1$.
For the derivatives we obtain
\[
 \norm*{\frac{w\circ f_n}{z_{f_n}}-\frac{w\circ f}{z_f}}_1
 \le\frac{\norm{w\circ f_n-w\circ f}_1}{z_{f_n}}
       +z_f\abs*{\frac1{z_{f_n}}-\frac1{z_f}}\longrightarrow0.
\]
By \NamedRef{Lemma}{lem:vitali},
the derivatives
$\TimeDerivative{F_{f_n}}$
together with
$\TimeDerivative{F_f}$
form a uniformly integrable family.
Since the primitives vanish at zero,
we have
\[
 \sup_{t\in I}\abs{F_{f_n}(t)-F_f(t)}
 \le\norm{\TimeDerivative{F_{f_n}}-\TimeDerivative{F_f}}_1\longrightarrow0.
\]

Since
$\LModel_p[d](f_n,f)\to0$,
the sequence
$f_n$
converges to
$f$
in measure.
Applying \NamedRef{Lemma}{lem:clock-composition} with
$k_n=f_n$,
$k=f$,
$H_n=F_{f_n}$,
and
$H=F_f$,
we obtain
\[
 \ClockMap_{p,d}f_n=f_n\circ F_{f_n}^{-1}\longrightarrow
 f\circ F_f^{-1}=\ClockMap_{p,d}f
 \quad\text{in measure}.
\]

Next let
$\set{g_n}_{n\in\Nzero}$
be a sequence in
$M(I,A)$
converging to
$g$
in measure.
Since
$w^{-1}$
is continuous,
$w^{-1}\circ g_n$
converges to
$w^{-1}\circ g$
in measure.
Indeed,
every subsequence has a further subsequence along which
$g_n$
converges to
$g$
almost everywhere.
The bound
$0<w^{-1}\le1$
implies uniform integrability.
Thus \NamedRef{Lemma}{lem:vitali} yields convergence in
$\LModel^1(I,m)$.
Hence
$b_{g_n}\to b_g>0$.
Put
$c=\inf(\set{b_g}\cup\set{b_{g_n}\mid n\in\Nzero})>0$.
We obtain
\[
 \sup_{t\in I}\abs{G_{g_n}(t)-G_g(t)}
 \le\norm*{\frac{w^{-1}\circ g_n}{b_{g_n}}-\frac{w^{-1}\circ g}{b_g}}_1
 \longrightarrow0.
\]
Moreover,
$\TimeDerivative{G_{g_n}}$
and
$\TimeDerivative{G_g}$
are bounded above by
$1/c$
almost everywhere.
Thus we may apply \NamedRef{Lemma}{lem:clock-composition} with
$k_n=g_n$,
$k=g$,
$H_n=G_{g_n}$,
and
$H=G_g$.
Putting
$f_n=\InverseClockMap_{p,d}g_n$
and
$f=\InverseClockMap_{p,d}g$,
we see that
$f_n$
converges in measure to
$f$.
Moreover,
by \eqref{eq:clock-moment} we obtain
\[
 \int_I d(f_n(s),a_0)^p\,dm(s)=b_{g_n}^{-1}-1
 \longrightarrow b_g^{-1}-1=\int_I d(f(s),a_0)^p\,dm(s).
\]

For
$s\in I$
put
$v_n(s)=d(f_n(s),a_0)^p$
and
$v(s)=d(f(s),a_0)^p$.
Then
$v_n\to v$
in measure,
and by \eqref{eq:clock-moment} their integrals converge to the integral of
$v$.
We prove that
$\norm{v_n-v}_1\to0$.
For the sake of contradiction,
suppose that this convergence fails.
Then there exist
$\eps>0$
and a subsequence
$\set{v_{n_j}}_{j\in\Nzero}$
such that for all
$j$
we have
$\norm{v_{n_j}-v}_1\ge\eps$.
By convergence in measure we can take a further subsequence such that
$v_{n_{j_k}}\to v$
almost everywhere.
Applying Scheffé's theorem (see \cite[Theorem~2.8.9, p.~135]{BogachevI}) to this subsequence,
we obtain
$\norm{v_{n_{j_k}}-v}_1\to0$,
a contradiction.
Thus
$\norm{v_n-v}_1\to0$,
and by \NamedRef{Lemma}{lem:vitali} the family
$\set{v_n}_{n\in\Nzero}$
is uniformly integrable.
For
$s\in I$,
the triangle inequality yields
\[
 d(f_n(s),f(s))^p\le 2^{p-1}\bigl(v_n(s)+v(s)\bigr).
\]
The functions on the right converge in
$\LModel^1(I,m)$
and hence form a uniformly integrable family.
The functions on the left are therefore uniformly integrable and converge to zero in measure.
Applying \NamedRef{Lemma}{lem:vitali} once more,
we obtain
\[
 \LModel_p[d](f_n,f)^p=\int_I d(f_n(s),f(s))^p\,dm(s)\longrightarrow0.
\]

Finally,
let
$\MetricSpace{A}{d}$
be an arbitrary nonempty metric space.
Take a sequence
$\set{h_n}_{n\in\Nzero}$
and its limit
$h$
in
$\LModel^p_d(I,A)$
for the forward map or in
$M(I,A)$
for the inverse map.
In each case choose representatives with separable ranges for all terms and the limit.
In the metric completion
$\MetricSpace{\widehat A}{\widehat d}$
of
$\MetricSpace{A}{d}$
put
\[
 B=\cl_{\widehat A}\left(\set{a_0}\cup h(I)\cup
             \bigcup_{n\in\Nzero}h_n(I)\right)
\]
and let
$b=\widehat d\restr_{B\times B}$.
Then
$\MetricSpace{B}{b}$
is complete and separable.
Every open subset of
$B$
can be written as
$B\cap U$
for some open subset
$U$
of
$\widehat A$.
For each
$u\in\set{h}\cup\set{h_n\mid n\in\Nzero}$
we have
$u^{-1}(B\cap U)=u^{-1}(A\cap U)$.
Thus
$u$
is measurable as a map into
$B$.
Since
$d$
and
$b$
coincide on
$(A\cap B)\times(A\cap B)$,
the distances from the base point remain unchanged,
and so do the integrals defining the time changes.
The values after the time changes also belong to
$A\cap B$.
Thus the convergence in both directions established for the target
$\MetricSpace{B}{b}$
holds for
$\MetricSpace{A}{d}$
as well.
\end{proof}

\subsection{Main Theorems~\ref*{thm:l-recognition} and \ref*{cor:constants-fixed-pairs} on function spaces and constant functions}
We transfer the time change on the interval to a Polish space endowed with an atomless Borel probability measure.
We keep the following isomorphism fixed when changing the metric on the target or the exponent.

\begin{theorem}[{A consequence of Bogachev \cite[Definition~9.2.1, Theorem~9.2.2, p.~275]{Bogachev}}]\label{thm:standard-atomless}
Let
$Q$
be a Polish space and let
$\lambda$
be a Borel probability measure on
$Q$.
If
$\lambda$
is atomless,
then there exist Borel sets
$Q_0\subset Q$
and
$I_0\subset I$
of full measure and a bijection
$\theta\colon Q_0\to I_0$
which is Borel measurable in both directions and satisfies
$\theta\Pushforward(\lambda\restr_{Q_0})=m\restr_{I_0}$
as an equality of Borel measures on
$I_0$.
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{thm:standard-atomless}]
By Bogachev's theorem,
for the completed measures there exist measurable sets
$E\subset Q$
and
$F\subset I$
of full measure and a measure-preserving bijection
$\varphi\colon E\to F$
which is measurable in both directions.
We use countable bases of
$Q$
and
$I$
to restrict this isomorphism to an isomorphism between Borel sets.

Let
$\mathcal U$
be a countable base of
$I$.
For each
$U\in\mathcal U$,
the symmetric difference of
$\varphi^{-1}(U\cap F)$
and some Borel set
$B_U\subset Q$
is contained in a Borel null set
$N_U$.
Take a Borel null set
$N$
containing
$Q\setminus E$
and put
\[
 X=Q\setminus\Bigl(N\cup\bigcup_{U\in\mathcal U}N_U\Bigr).
\]
Then
$X$
is a Borel subset of
$E$
of full measure.
Since
$(\varphi\restr_X)^{-1}(U)=X\cap B_U$,
the map
$\varphi\restr_X\colon X\to I$
is Borel measurable.
Similarly,
using a countable base of
$Q$,
we take a Borel set
$Y\subset F$
of full measure such that
$\varphi^{-1}\restr_Y\colon Y\to Q$
is Borel measurable.
Put
\[
 Q_0=(\varphi\restr_X)^{-1}(Y),\qquad
 I_0=(\varphi^{-1}\restr_Y)^{-1}(X).
\]
Both sets are Borel and have full measure by the measure-preserving property.
Since
$\varphi(Q_0)=\varphi(X)\cap Y=I_0$,
$\theta=\varphi\restr_{Q_0}$
is as required.
\end{proof}

The following pullback preserves both the pushforward measures and the integral metrics.
\begin{lemma}\label{lem:domain-transfer}
Let
$Q$
be a Polish space,
let
$\lambda$
be an atomless Borel probability measure on
$Q$,
and let
$\theta\colon Q_0\to I_0$
be an isomorphism as in \NamedRef{Theorem}{thm:standard-atomless}.
Then for every nonempty metrizable space
$A$
the pullback by
$\theta$
induces a homeomorphism
\[
 J\colon M(I,A)\to M_\lambda(Q,A)
\]
which sends each constant function to the constant function with the same value.
For every
$h\in M(I,A)$
we have
$(Jh)\Pushforward\lambda=h\Pushforward m$.
Moreover,
for every
$d\in\yometsp{A}$
and
$1\le p<\infty$,
the restriction of
$J$
\[
 J_{p,d}\colon\LModel^p_d(I,A)\to\LModel^p_{\lambda,d}(Q,A)
\]
is a surjective isometry.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:domain-transfer}]
The inverse images of Borel null sets under both
$\theta$
and
$\theta^{-1}$
are Borel null sets.
Thus the two maps remain measurable and preserve the measures after completion.
Fix
$a_0\in A$.
For
$f\in M(I,A)$,
choose a representative and define a representative of
$Jf$
by
\[
 Jf\colon Q\to A,\qquad
 (Jf)(q)=
 \begin{cases}
 f(\theta(q))& (q\in Q_0),\\
 a_0& (q\in Q\setminus Q_0).
 \end{cases}
\]
Since the isomorphism preserves the measures,
$J$
is well defined on equivalence classes,
preserves the property of being essentially separably valued,
and preserves the values of constant functions.
Let
$K\colon M_\lambda(Q,A)\to M(I,A)$
be the pullback by
$\theta^{-1}$.
For representatives of
$f\in M(I,A)$
and
$u\in M_\lambda(Q,A)$,
we have
\[
 (KJf)\restr_{I_0}=(f\restr_{I_0})\circ\theta\circ\theta^{-1}=f\restr_{I_0},
 \qquad
 (JKu)\restr_{Q_0}=(u\restr_{Q_0})\circ\theta^{-1}\circ\theta=u\restr_{Q_0}.
\]
Thus
$K=J^{-1}$
on equivalence classes.
Moreover,
for
$h\in M(I,A)$
and a Borel set
$D\subset A$
we have
\begin{align*}
 \lambda((Jh)^{-1}(D))
 &=\lambda(\theta^{-1}(h^{-1}(D)\cap I_0))\\
 &=m(h^{-1}(D)\cap I_0)=m(h^{-1}(D)).
\end{align*}
Thus the pushforward measures are preserved.
Fix
$d\in\yometsp{A}$.
For
$f,g\in M(I,A)$
consider the measurable maps
\[
 \begin{aligned}
 r_I\colon I&\to[0,\infty),& t&\mapsto d(f(t),g(t)),\\
 r_Q\colon Q&\to[0,\infty),& q&\mapsto d((Jf)(q),(Jg)(q)).
 \end{aligned}
\]
Since
$r_Q\restr_{Q_0}=(r_I\restr_{I_0})\circ\theta$
and
$\theta\Pushforward(\lambda\restr_{Q_0})=m\restr_{I_0}$,
we obtain
\[
 (r_Q)\Pushforward\lambda=(r_I\restr_{I_0})\Pushforward\bigl(\theta\Pushforward(\lambda\restr_{Q_0})\bigr)=(r_I)\Pushforward m.
\]
For every
$\eps>0$,
comparing the measures of
$(\eps,\infty)$
under these two pushforwards,
we see that
$J$
and
$J^{-1}$
preserve convergence in measure.
For
$1\le p<\infty$,
integrating
$t\mapsto t^p$
against the two pushforwards yields
\[
 \int_Q d((Jf)(q),(Jg)(q))^p\,d\lambda(q)=\int_I d(f(t),g(t))^p\,dm(t).
\]
Taking
$g=c_{a_0}$,
we see that the moments are preserved.
Thus
$J_{p,d}$
is bijective,
and the integral identity shows that it preserves distances.
\end{proof}

We can now apply Niemiec's theorem to the space obtained by changing the time parameter.
\begin{theorem}[Main theorem]\label{thm:l-recognition}
Let
$Q$
be a Polish space and let
$\lambda$
be an atomless Borel probability measure on
$Q$.
Let
$A$
be a metrizable space containing at least two points,
and let
$d\in\yometsp{A}$
and
$1\le p<\infty$.
Then
\[
\LModel^p_{\lambda,d}(Q,A)\cong\HilbertSpace{\kappa_A}
\]
if and only if
$A$
is completely metrizable.
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{thm:l-recognition}]
By the isomorphism in \NamedRef{Lemma}{lem:domain-transfer},
we may take
$I$
as the domain.
If
$A$
is completely metrizable,
then by \NamedRef{Theorems}{thm:measurable-hilbert} and \ref{thm:time-change} we have
\[
 \LModel^p_d(I,A)\xrightarrow[\cong]{\ClockMap_{p,d}}M(I,A)
 \cong\HilbertSpace{\max\set{\TopWeight(m),\TopWeight(A)}}.
\]
Applying the argument in the proof of \NamedRef{Lemma}{lem:function-density} to the interval
$I$
and Lebesgue probability measure
$m$,
we obtain
$\TopWeight(m)=\aleph_0$.
Moreover,
the inequalities between weight and density established in the proof of \NamedRef{Lemma}{lem:model-density} imply that
$\max\set{\aleph_0,\TopWeight(A)}=\kappa_A$.

Conversely,
if
$\LModel^p_d(I,A)$
is homeomorphic to a Hilbert space,
then by \NamedRef{Lemma}{lem:closed-constants} its closed subspace of constant functions is completely metrizable.
Take a complete compatible metric
$\rho$
on
$c_A(A)$.
Since
$c_A\colon A\to c_A(A)$
is a homeomorphism,
the metric
$(a,b)\mapsto\rho(c_a,c_b)$
on
$A$
is complete and compatible.
\end{proof}

We next change the metric and the exponent simultaneously.
We can choose a homeomorphism between the function spaces compatible with the homeomorphism in \NamedRef{Theorem}{cor:dirac-fixed-pairs}.

\begin{theorem}[Main theorem]\label{cor:constants-fixed-pairs}
Let
$Q$
be a Polish space,
let
$\lambda$
be an atomless Borel probability measure on
$Q$,
and let
$A$
be a metrizable space containing at least two points.
Fix
$a_0\in A$
and let
$d,e\in\yometsp{A}$
and
$1\le p,q<\infty$.
Then there exists a homeomorphism
\[
 V\colon\LModel^p_{\lambda,d}(Q,A)\to\LModel^q_{\lambda,e}(Q,A)
\]
which fixes every constant function and has the following property.
For every
$f\in\LModel^p_{\lambda,d}(Q,A)$
we have
\[
 (Vf)\Pushforward\lambda=(\InverseMeasureMap_{q,e}\circ \MeasureMap_{p,d})(f\Pushforward\lambda).
\]
\end{theorem}
\begin{proof}[Proof of \NamedRef{Theorem}{cor:constants-fixed-pairs}]
Take the pullback
$J$
in \NamedRef{Lemma}{lem:domain-transfer} and its restrictions
$J_{p,d},J_{q,e}$.
By \NamedRef{Lemma}{lem:measure-topology},
the topology of
$M(I,A)$
is the same for both metrics.
Thus by \NamedRef{Theorem}{thm:time-change},
the map
\[
 V=J_{q,e}\circ\InverseClockMap_{q,e}\circ\ClockMap_{p,d}\circ J_{p,d}^{-1}
\]
is a homeomorphism.
For
$a\in A$,
denote the classes of constant functions on
$I$
and
$Q$
by
$c_a^I,c_a^Q$,
respectively.
Then
\[
 V(c_a^Q)
 =J_{q,e}\bigl(\InverseClockMap_{q,e}(\ClockMap_{p,d}c_a^I)\bigr)
 =J_{q,e}(c_a^I)=c_a^Q.
\]
Next,
for
$f\in\LModel^p_{\lambda,d}(Q,A)$
put
$h=J_{p,d}^{-1}f$.
We have
$f\Pushforward\lambda=\Law(h)\in\WModel_{p,d}(A)$.
Hence applying \eqref{eq:clock-law} twice,
we obtain
\begin{align*}
 (Vf)\Pushforward\lambda
 &=\Law\bigl(\InverseClockMap_{q,e}(\ClockMap_{p,d}h)\bigr)\\
 &=\InverseMeasureMap_{q,e}\bigl(\MeasureMap_{p,d}(\Law(h))\bigr)
   =(\InverseMeasureMap_{q,e}\circ \MeasureMap_{p,d})(f\Pushforward\lambda).\qedhere
\end{align*}
\end{proof}

The absolute retract property requires no completeness assumption on the target.
\begin{corollary}\label{cor:l-absolute-retract}
Let
$Q$
be a Polish space,
let
$\lambda$
be an atomless Borel probability measure on
$Q$,
let
$\MetricSpace{A}{d}$
be a nonempty metric space,
and let
$1\le p<\infty$.
Then
$\LModel^p_{\lambda,d}(Q,A)$
is an absolute retract.
\end{corollary}
\begin{proof}[Proof of \NamedRef{Corollary}{cor:l-absolute-retract}]
By \NamedRef{Theorem}{thm:measurable-recognition},
the space
$M(I,A)$
is an AR.
Since the AR property is invariant under homeomorphisms,
it follows from \NamedRef{Theorem}{thm:time-change} and \NamedRef{lemma}{lem:domain-transfer} that
$\LModel^p_{\lambda,d}(Q,A)$
is also an AR.
\end{proof}

\subsection{Completeness of the integral metric}
By \NamedRef{Theorem}{cor:constants-fixed-pairs},
changing the compatible metric does not affect the topological type of the function space.
Completeness of the integral metric itself depends on the choice of a compatible metric.
We first recall a completeness result for exponents greater than
$1$.

\begin{theorem}[{Gigli--Tyulenev \cite[arXiv version, Section~2.1, p.~6]{GigliTyulenev2021}}]\label{thm:lp-complete-cited}
Let
$\MetricSpace{Q}{b}$
be a complete separable metric space,
let
$\lambda$
be a Borel probability measure on
$Q$,
and let
$\MetricSpace{A}{d}$
be a nonempty complete metric space.
If
$1<p<\infty$,
then the space of Borel maps with separable range and finite moment of order
$p$,
identified up to equality almost everywhere,
is complete with respect to
$\LModel_p[d]$.
\end{theorem}

Passing to Borel representatives allows us to use this result for the completed measure.
We also include the endpoint
$p=1$.
\begin{lemma}\label{lem:lp-completeness}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$(Q,\lambda)$
be a probability space as in \NamedRef{Definition}{def:metric-models},
and let
$1\le p<\infty$.
Then
$\MetricSpace{\LModel^p_{\lambda,d}(Q,A)}{\LModel_{p}[d]}$
is complete if and only if
$\MetricSpace{A}{d}$
is complete.
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:lp-completeness}]
Assume that
$d$
is complete.
Choose a complete compatible metric
$b$
on
$Q$.
Then
$\MetricSpace{Q}{b}$
is complete and separable,
and
$\lambda$
is a finite Borel measure.
Let
$f\colon Q\to A$
be a representative with separable range.
Take a countable base
$\mathcal U$
of
$f(Q)$.
For each
$U\in\mathcal U$,
choose a Borel set
$B_U\subset Q$
such that
$f^{-1}(U)\mathbin{\triangle}B_U$
is contained in a Borel null set
$N_U$.
Put
$N=\bigcup_{U\in\mathcal U}N_U$.
On
$Q\setminus N$
the inverse image of each
$U\in\mathcal U$
is
$B_U\setminus N$.
Hence the restriction of
$f$
to
$Q\setminus N$
is Borel measurable.
Assigning a fixed value on
$N$
produces a Borel representative with separable range.
Thus for
$1<p<\infty$
we can apply \NamedRef{Theorem}{thm:lp-complete-cited}.
For
$p=1$,
put
$(\sqrt d)(x,y)=\sqrt{d(x,y)}$
for
$x,y\in A$.
For
$r,s\ge0$,
the inequality
$\sqrt{r+s}\le\sqrt r+\sqrt s$
implies the triangle inequality for
$\sqrt d$.
Since the Cauchy sequences for
$d$
and
$\sqrt d$
coincide,
$\MetricSpace{A}{\sqrt d}$
is complete.
The metric
$\sqrt d$
induces the same topology as
$d$,
and the second moment for
$\sqrt d$
equals the first moment for
$d$.
For every
$f,g\in\LModel^1_{\lambda,d}(Q,A)$
we have
\[
 \LModel_2[\sqrt d](f,g)^2=\LModel_1[d](f,g).
\]
Thus completeness for exponent
$2$
with target metric
$\sqrt d$
implies completeness for exponent
$1$
with target metric
$d$.
Conversely,
if the function space is complete,
then by \NamedRef{Lemma}{lem:closed-constants} the closed subspace of constant functions is complete.
This subspace is isometric to
$\MetricSpace{A}{d}$.
\end{proof}
\subsection{Images in the metric completions}

When we complete the target space,
we characterize the images of the original Wasserstein space and function space in terms of
$\sigma$-compact
subsets of the original target.
We first recall a result on completeness of Wasserstein spaces.

\begin{theorem}[{Mardare--Panangaden--Plotkin \cite[Theorem~2.7, p.~7]{MardarePanangadenPlotkin2018}}]\label{thm:w-complete}
Let
$\MetricSpace{Y}{\rho}$
be a nonempty metric space and let
$1\le p<\infty$.
If
$\rho$
is complete,
then
$\MetricSpace{\WModel_{p,\rho}(Y)}{\WModel_p[\rho]}$
is complete.
\end{theorem}

To prove density of the two images,
we use the following approximation by maps with finite range.

\begin{lemma}\label{lem:completion-quantization}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$\MetricSpace{\widehat A}{\widehat d}$
be its metric completion,
and let
$i\colon A\to\widehat A$
be the inclusion.
Let
$1\le p<\infty$.
Then for every
$\theta\in\WModel_{p,\widehat d}(\widehat A)$
and every
$\eps>0$
there exists a Borel map
$q\colon\widehat A\to A$
with finite range such that
\begin{equation}\label{eq:completion-quantization}
 \int_{\widehat A}\widehat d(x,i(q(x)))^p\,d\theta(x)<2\eps^p.
\end{equation}
\end{lemma}
\begin{proof}[Proof of \NamedRef{Lemma}{lem:completion-quantization}]
Fix
$a_0\in A$
and for
$x\in\widehat A$
put
$r(x)=\widehat d(x,i(a_0))^p$.
Since
$r\theta$
is a finite Radon measure (see \cite[Lemma~7.1.11]{Bogachev}),
we can take a compact set
$H\subset\widehat A$
such that
$\int_{\widehat A\setminus H} r\,d\theta<\eps^p$.
We may enlarge
$H$
to include
$i(a_0)$.
Since
$i(A)$
is dense and
$H$
is compact,
we can choose a positive integer
$k$
and points
$b_0,\ldots,b_{k-1}\in A$
such that the balls
$U_j=\yoopenball{i(b_j)}{\eps}{\widehat d}$
with
$0\le j<k$
cover
$H$.
For
$0\le j<k$
put
\[
 D_j=(H\cap U_j)\setminus\bigcup_{0\le s<j}U_s.
\]
These are pairwise disjoint Borel sets whose union is
$H$.
For
$0\le j<k$
and
$x\in D_j$
put
$q(x)=b_j$,
and for
$x\in\widehat A\setminus H$
put
$q(x)=a_0$.
Then
$q$
is Borel measurable.
Since on
$H$
we have
$\widehat d(x,i(q(x)))<\eps$,
we obtain
\[
 \int_{\widehat A}\widehat d(x,i(q(x)))^p\,d\theta(x)
 \le \eps^p\theta(H)+\int_{\widehat A\setminus H}r\,d\theta<2\eps^p.\qedhere
\]
\end{proof}

For bounded metrics and
$p=1$,
Banakh proved that an isometric embedding induces an isometric embedding between Wasserstein spaces (see \cite[English translation, Proposition~4.7, p.~95]{Banakh1995ProbabilityII}).
For arbitrary
$p$,
Mardare,
Panangaden,
and Plotkin proved this assertion for the inclusion of a closed subspace (see \cite[Lemma~2.5~(1), pp.~5--6]{MardarePanangadenPlotkin2018}).
The image of a space in its completion need not be closed.
We therefore restrict the couplings to products of
$\sigma$-compact
sets of full marginal measure.

\begin{proposition}\label{prop:actual-completions}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$\MetricSpace{\widehat A}{\widehat d}$
be its metric completion,
and let
$1\le p<\infty$.
Then the inclusion
$i\colon A\to\widehat A$,
$i(a)=a$,
induces the map
\[
 i\Pushforward\colon\WModel_{p,d}(A)\to\WModel_{p,\widehat d}(\widehat A),\qquad\mu\mapsto i\Pushforward\mu
\]
which is an isometric embedding with dense image into a complete space.
\end{proposition}
\begin{proof}[Proof of \NamedRef{Proposition}{prop:actual-completions}]
Take
$\mu,\nu\in\WModel_{p,d}(A)$.
By the Radon property there exist
$\sigma$-compact
sets
$K,L\subset A$
such that
$\mu(K)=\nu(L)=1$.
The sets
$K,L$
are Borel in
$\widehat A$.
Every coupling
$\pi$
of
$i\Pushforward\mu,i\Pushforward\nu$
satisfies
$\pi(K\times L)=1$.
Let
$j\colon K\times L\to A\times A$
be the inclusion.
Then the maps
\[
 \pi\mapsto j\Pushforward(\pi\restr_{K\times L}),
 \qquad \gamma\mapsto(i\times i)\Pushforward\gamma
\]
are inverses of each other between
$\Gamma(i\Pushforward\mu,i\Pushforward\nu)$
and
$\Gamma(\mu,\nu)$.
Indeed,
restriction to a Borel set and pushforward under a continuous map preserve the Radon property.
Moreover,
every
$\gamma\in\Gamma(\mu,\nu)$
assigns full measure to
$K\times L$.
Since both operations preserve the transportation cost,
we have
\[
 \WModel_p[\widehat d](i\Pushforward\mu,i\Pushforward\nu)=\WModel_p[d](\mu,\nu).
\]

We next prove density.
Take
$\theta\in\WModel_{p,\widehat d}(\widehat A)$
and
$\eps>0$.
By \NamedRef{Lemma}{lem:completion-quantization},
take a Borel map
$q\colon\widehat A\to A$
with finite range satisfying \eqref{eq:completion-quantization}.
Since
$q\Pushforward\theta$
is a finitely supported probability measure on
$A$,
it belongs to
$\WModel_{p,d}(A)$.
Define
$\psi\colon\widehat A\to\widehat A\times\widehat A$
by
$\psi(a)=(a,i(q(a)))$.
The fibers of
$q$
form a finite Borel partition of
$\widehat A$.
On each fiber the map
$\psi$
is continuous,
so it is Borel measurable.
Each restriction of
$\theta$
to a fiber is Radon.
Thus
$\psi\Pushforward\theta$
is a finite sum of Radon measures.
Its marginals are
$\theta$
and
$i\Pushforward(q\Pushforward\theta)$.
By \eqref{eq:completion-quantization} we obtain
\[
 \WModel_p[\widehat d](\theta,i\Pushforward(q\Pushforward\theta))^p
 \le\int_{\widehat A}\widehat d(a,i(q(a)))^p\,d\theta(a)<2\eps^p.
\]
Since
$\eps>0$
is arbitrary,
the set
$i\Pushforward(\WModel_{p,d}(A))$
is dense.
Since
$\MetricSpace{\widehat A}{\widehat d}$
is complete,
it follows from \NamedRef{Theorem}{thm:w-complete} that
$\MetricSpace{\WModel_{p,\widehat d}(\widehat A)}{\WModel_p[\widehat d]}$
is complete.
\end{proof}

We next identify the measures in this image without assuming that
$A$
is Borel in its completion.
\begin{proposition}\label{prop:measure-image}
Use the notation of \NamedRef{Proposition}{prop:actual-completions}.
Then a measure
$\theta\in\WModel_{p,\widehat d}(\widehat A)$
belongs to the image of
$i\Pushforward$
if and only if there exists a
$\sigma$-compact
set
$K\subset A$
such that
$\theta(K)=1$.
\end{proposition}
\begin{proof}[Proof of \NamedRef{Proposition}{prop:measure-image}]
Assume that
$\theta=i\Pushforward\mu$
for some
$\mu\in\WModel_{p,d}(A)$.
For each
$n\in\Nzero$,
by the Radon property we can take a compact set
$K_n\subset A$
such that
$\mu(K_n)>1-2^{-(n+1)}$.
Then
$K=\bigcup_{n\in\Nzero}K_n$
is a Borel subset of
$\widehat A$
and
$\theta(K)=\mu(K)=1$.
Conversely,
let
$K\subset A$
be a
$\sigma$-compact
set such that
$\theta(K)=1$.
Let
$j\colon K\to A$
be the inclusion and put
$\mu=j\Pushforward(\theta\restr_K)$.
Then
$\mu$
is a Radon probability measure satisfying
$i\Pushforward\mu=(i\circ j)\Pushforward(\theta\restr_K)=\theta$.
For every
$a_0\in A$
we have
\[
 \int_A d(a,a_0)^p\,d\mu(a)
 =\int_{\widehat A}\widehat d(x,i(a_0))^p\,d\theta(x)<\infty.
\]
Hence
$\mu\in\WModel_{p,d}(A)$.
\end{proof}

For functions we apply the approximation in \NamedRef{Lemma}{lem:completion-quantization} to the pushforward of Lebesgue measure.
\begin{proposition}\label{prop:function-completion}
Let
$\MetricSpace{A}{d}$
be a nonempty metric space,
let
$\MetricSpace{\widehat A}{\widehat d}$
be its metric completion,
and let
$1\le p<\infty$.
Then the inclusion
$i\colon A\to\widehat A$
induces the map
\[
 i_\#\colon\LModel^p_d(I,A)\to\LModel^p_{\widehat d}(I,\widehat A),\qquad f\mapsto i\circ f
\]
which is an isometric embedding with dense image into a complete space.
\end{proposition}
\begin{proof}[Proof of \NamedRef{Proposition}{prop:function-completion}]
For every
$f,g\in\LModel^p_d(I,A)$
we have
\[
 \LModel_p[\widehat d](i_\#f,i_\#g)^p
 =\int_I\widehat d(i(f(t)),i(g(t)))^p\,dm(t)
 =\LModel_p[d](f,g)^p.
\]
The target space is complete by \NamedRef{Lemma}{lem:lp-completeness}.
Take
$h\in\LModel^p_{\widehat d}(I,\widehat A)$
and
$\eps>0$.
By \NamedRef{Lemma}{lem:law-moment},
the measure
$\theta=h\Pushforward m$
belongs to
$\WModel_{p,\widehat d}(\widehat A)$.
By \NamedRef{Lemma}{lem:completion-quantization},
choose a Borel map
$q\colon\widehat A\to A$
with finite range satisfying \eqref{eq:completion-quantization}.
Choose a representative of
$h$.
Then
$f=q\circ h$
is measurable and has finite range.
Hence it belongs to
$\LModel^p_d(I,A)$,
and
\[
 \LModel_p[\widehat d](h,i_\#f)^p
 =\int_{\widehat A}\widehat d(x,i(q(x)))^p\,d\theta(x)<2\eps^p.
\]
Thus the image of
$i_\#$
is dense.
\end{proof}

The condition on a measure in \NamedRef{Proposition}{prop:measure-image} has the following counterpart for functions.
\begin{proposition}\label{prop:function-image}
Use the notation of \NamedRef{Proposition}{prop:function-completion}.
Then an element
$h\in\LModel^p_{\widehat d}(I,\widehat A)$
belongs to the image of
$i_\#$
if and only if there exists a
$\sigma$-compact
set
$K\subset A$
in which
$h$
takes its values almost everywhere.
\end{proposition}
\begin{proof}[Proof of \NamedRef{Proposition}{prop:function-image}]
If
$h=i_\#f$
for some
$f\in\LModel^p_d(I,A)$,
then applying \NamedRef{Lemmas}{lem:strong-radon-host} and \ref{lem:strong-separable} to
$f$,
we see that
$f$
takes its values almost everywhere in some
$\sigma$-compact
set
$K\subset A$.
Conversely,
choose a representative of
$h$
and a
$\sigma$-compact
set
$K\subset A$
such that
$h(t)\in K$
for almost every
$t\in I$.
Put
$E=h^{-1}(K)$.
Since
$K$
is a Borel subset of
$\widehat A$,
the set
$E$
is measurable,
and by assumption
$m(E)=1$.
Choose
$a_0\in A$
and define
$f\colon I\to A$
to coincide on
$E$
with
$h$
and to take the value
$a_0$
elsewhere.
For any open set
$U\subset A$,
take an open set
$V\subset\widehat A$
such that
$U=A\cap V$.
Then
\[
 f^{-1}(U)=
 \begin{cases}
 E\cap h^{-1}(V) & (a_0\notin U),\\
 (E\cap h^{-1}(V))\cup(I\setminus E) & (a_0\in U).
 \end{cases}
\]
Thus
$f$
is measurable and its range is contained in the separable subspace
$K\cup\set{a_0}$.
Since
$i\circ f=h$
almost everywhere,
the function
$f$
has finite moment of order
$p$
and
$i_\#f=h$.
\end{proof}

\end{document}